\documentclass[11pt,a4paper,twoside]{article}
\usepackage[width=153mm,top=28mm,bottom=28mm,headheight=15pt,headsep=7.5mm,footskip=12mm,centering]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \input{glyphtounicode}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools,needspace,fancyhdr,booktabs}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={Which bound states survive the massless limit? The Kac-Smilga count in supersymmetric matrix quantum mechanics},pdfauthor={Bodi Shaibat},pdfsubject={Mathematical physics}}
\allowdisplaybreaks[1]

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3ex plus -.7ex minus -.2ex}{1.35ex plus .25ex}{\normalfont\large\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.7ex plus -.7ex minus -.2ex}{1ex plus .2ex}{\normalfont\normalsize\bfseries\raggedright}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\renewcommand{\l@section}[2]{\@dottedtocline{1}{0pt}{1.75em}{#1}{#2}}
\renewcommand{\tableofcontents}{\par\medskip\centerline{\normalsize\bfseries Contents}\smallskip\begingroup\small\@starttoc{toc}\endgroup}
\makeatother
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\g}{\mathfrak g}
\newcommand{\Lfr}{\mathfrak l}
\newcommand{\nfr}{\mathfrak n}

\newcommand{\ad}{\operatorname{ad}}
\newcommand{\id}{\mathbf 1}

\newcommand{\su}{\mathfrak{su}}
\newcommand{\Spn}{\operatorname{Spin}}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\F}{\mathcal F}
\newcommand{\HH}{\mathcal H}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\providecommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\claim}[2]{\par\needspace{4\baselineskip}\medskip\noindent\textbf{#1. #2.}\quad}
\newcommand{\sub}[1]{\par\smallskip\noindent\textit{#1.}\quad}
\DeclareMathOperator{\skewp}{skew}
\DeclareMathOperator{\sym}{sym}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Which bound states survive the massless limit?}{opening}
\begin{center}
{\LARGE\bfseries Which bound states survive the massless limit?\par}
{\large The Kac--Smilga count in supersymmetric matrix quantum mechanics\par}\vspace{12pt}
{\large Bodi Shaibat\par}
\vspace{4pt}
{\small Independent research \enspace$\cdot$\enspace Mathematics undergraduate, UNSW Sydney, Australia\par}
\vspace{2pt}
{\small \href{mailto:b.shaibat@student.unsw.edu.au}{b.shaibat@student.unsw.edu.au}
\enspace$\cdot$\enspace \href{https://orcid.org/0009-0007-8783-7960}{ORCID 0009-0007-8783-7960}\par}
\vspace{5pt}
{\small\itshape Preprint, version 1.0\quad $\cdot$\quad 27 December 2026\quad $\cdot$\quad \href{https://doi.org/10.5281/zenodo.25678328}{doi:10.5281/zenodo.25678328}\par}
\end{center}
\begin{abstract}
A mass deformation traps states that can escape to infinity when the mass vanishes. How many zero-energy states remain square integrable? We propose a proof of the Kac--Smilga count for supersymmetric matrix quantum mechanics with sixteen supercharges and any fixed compact semisimple metric Lie algebra. With inner gauge invariance and the specified fermion lift, the flat kernel carries the permutation representation on conjugacy classes of $\mathfrak{su}(2)$ homomorphisms whose Lie algebra centralizer is zero. Every such state is even. We compare the massive spectrum with the motion of separated clusters and exclude loss of norm at intermediate distances. A spatial cutoff then recovers the projection onto the flat kernel in operator norm, with error $O(\sqrt m)$ at radius $m^{-1/4}$ in units of coupling one.
\end{abstract}
\medskip
\noindent\textit{The test in $\mathfrak{so}(8)$.}
The mass deformation gives twelve ground states. Which linear combinations remain near the origin as the trap weakens? Let $P_m$ project onto this ground space and let $X_R$ measure whether the configuration lies in the ball of radius $R$. The proposed limit for the twelve eigenvalues on $\operatorname{ran} P_m$ is
\[
 \operatorname{spec}\big(P_m X_{m^{-1/4}}P_m\big|_{\operatorname{ran}P_m}\big)
 \ \longrightarrow\
 \big(1,1,\underbrace{0,\ldots,0}_{10}\big)
 \qquad(m\downarrow0),
\]
where eigenvalues are listed with multiplicity. The two-dimensional space selected by the large eigenvalues converges to the flat ground space. The other ten dimensions describe separated clusters. Section~\ref{sec:kscount} gives the subtraction for every diagram symmetry.
\vfill
\noindent\begin{minipage}{\linewidth}
\par
\smallskip
\emph{Correspondence.} I welcome questions, corrections and references to related work. I would be happy to discuss the argument \href{mailto:b.shaibat@student.unsw.edu.au}{by email}.\par
\smallskip
\emph{Author contribution and use of AI.} Bodi Shaibat set the research direction. OpenAI Codex developed the mathematical arguments, wrote the computational checks and drafted the manuscript. ChatGPT assisted with review and editing. The text is primarily AI-generated.
\end{minipage}
\clearpage

\tableofcontents
\vspace{2.1em}
\noindent\textit{Guide to the argument}\par
\smallskip
\noindent The count rests on two descriptions of a single finite-dimensional space. At positive mass, \eqref{eq:main} describes the action of the symmetries on the ground space by their action on the wells. In the small-mass limit, \eqref{eq:kslimitker} expresses the same representation as a sum over clusters. Comparing these formulas in Section~\ref{sec:kscount} gives the proposed count.
\medskip

\noindent To examine the limiting argument, start with \eqref{eq:ksnorm}. Its proof needs both the construction of an approximate state in each channel, \eqref{eq:kslift}, and an estimate on what can remain orthogonal to those states, \eqref{eq:ksball}. The first uses a correction in the transverse oscillator. The second uses induction on rank.
\medskip

\noindent For a direct test of survival, see Corollary~\ref{cor:cutoff}. It uses the positive-mass gap and the flat local estimate. It does not require the numerical count.
\medskip

\noindent To check the discrete symmetries, compare the filled fermion line in Section~4 with the transverse line in Section~11. The triality example in Section~\ref{sec:kscount} illustrates why the signs matter.
\clearpage
\section{The threshold question}
A quadratic trap can bind particles which would be free to separate in the original problem. Removing it changes the question from counting isolated minima to controlling square-integrable states at the edge of continuous spectrum. For a nonabelian gauge algebra there are several ways to separate, since a cluster may itself carry a normalizable state. Even if all candidate clusters are known, a sequence of unit vectors might spread over distances between two of the proposed scales.

\begin{theorem}[Proposed equivariant threshold count]\label{thm:main}
Fix a compact semisimple real metric Lie algebra $\g$ and use the Hamiltonian defined in \eqref{eq:D} with $h=1,m=0$ and the inner gauge condition below. Let $\mathcal E_*(\g)$ consist of the inner conjugacy classes of homomorphisms $\su(2)\to\g$ whose Lie algebra centralizer vanishes. With the exterior action on fermions specified below, the proposed isomorphism is
\[
 \ker_{L^2} H(1,0)\simeq \C[\mathcal E_*(\g)]
\]
as a representation of the metric automorphisms modulo inner automorphisms. The right side has its permutation action. Every vector is even and invariant under $\Spn(9)$.
\end{theorem}

For $\su(N)$, $N\ge2$, the prediction is one state. Orthogonal and symplectic algebras instead give partitions into distinct odd and distinct even parts of the respective defining dimensions. In the order $G_2,F_4,E_6,E_7,E_8$ one obtains $2,4,3,6,11$. Kac and Smilga gave the numerical pattern and its interpretation in terms of distinguished homomorphisms \cite{KS}. The question pursued here is whether the full normalizable kernel, with the finite group action retained, follows from the Hamiltonian. An isomorphism of representations does not pick canonical wavefunctions.

\paragraph{What survives.}
Let $P_m$ project onto $\ker H(1,m)$ in the original, unscaled coordinates. A family of massive vacua may be rotated by an arbitrary unitary inside each degenerate ground space. We therefore ask for a subspace that can be distinguished without following any particular basis. If $X_R$ is the indicator of the ball $|x|\le R$, the proposed estimate is
\[
 \big\|P_mX_{m^{-1/4}}P_m-P_0\big\|=O(\sqrt m)
 \qquad (m\downarrow0).
\]
The large eigenvalues of the compressed position measurement select the surviving subspace. Corollary~\ref{cor:cutoff} gives the argument and the range of other radii.

\paragraph{How the subtraction works.}
The argument has three parts. First the massive calculation M1--M5 counts all homomorphism classes, including the zero map. Next the comparison at a large length $L$ identifies all the states that can escape. For a proper Levi algebra $\mathfrak l=\mathfrak z\oplus\mathfrak s$ the center $\mathfrak z$ carries an abelian oscillator, while the derived algebra $\mathfrak s$ carries its own flat kernel. The normalizer takes invariants in this product. Finally KS16--KS18 compare the resulting direct sum with a partition of the homomorphisms by centralizer type. Induction on rank cancels precisely the contributions with nonzero centralizer.

The main analytic issue occurs before the subtraction. A construction of test vectors gives only one side of the comparison. KS9--KS11 treat concentration on successively smaller strata and KS14 tests compactness on arbitrary sequences of bounded rescaled energy. An omitted state at either step would affect the conclusion. The finite exceptional certificates in KS19 concern the Lie algebra calculation alone.

\paragraph{Earlier work.}
The deformation uses the plane-wave matrix model \cite{BMN,Expansion}. The massive multiplet and index questions have been studied in \cite{Protected,Super,Chang}. Sethi and Stern and Hasler and Hoppe proved the relevant spin invariance results \cite{SS,HH}. See also the asymptotic analysis for the rank-one system \cite{FG} and the work on orientifold points and continuum contributions \cite{HKR,LY,LYO}. Our strategy follows the $SU(N)$ threshold preprint \cite{T}, denoted by T below. In particular the normal oscillator, corrected lifts and exclusion of intermediate scales have direct antecedents in that work. The additional issues here concern arbitrary compact root systems, the stabilizer of each channel and the resulting finite group representations. All limits are at fixed algebra. In Sections 2--5 $H$ denotes the positive-mass Hamiltonian. From Section 6 onward an unqualified $H$ denotes the flat one.
\section{Conventions and the closed operators}
\label{sec:conv}

Take a real compact Lie algebra $\g$ with positive invariant metric.
Use the real bracket, which on Hermitian matrices is $(XY-YX)/i$.
Let $K=\operatorname{Int}(\g)$,
$L=\operatorname{Aut}_{\rm iso}(\g)$ and $\Gamma=L/K$.
The full space is $L^2(Y)\otimes\F$, $Y=\g^9$. Physical vectors are
$K$-invariant under simultaneous action on the argument and Clifford
fiber. There is no further quotient here. An additional compact component
projection can be taken at the end.
The center is orthogonal to the derived algebra, $K$ acts trivially on
the center, and $L$ is compact. For semisimple $\g$, $\Gamma$ is finite.
Indeed a skew derivation normalizes $\ad\g\subset\mathfrak{so}(\g)$.
Its component perpendicular to $\ad\g$ in the trace metric then both
normalizes and commutes with $\ad\g$, hence is zero by the derivation
identity and faithfulness. Thus $\operatorname{Lie}(L)=\ad\g$.
For a center the orthogonal group of that center acts separately.

Choose real symmetric $\gamma^i$ with
$\{\gamma^i,\gamma^j\}=2\delta_{ij}$ and $\gamma^1\cdots\gamma^9=1$.
Write $\gamma^{ij}=[\gamma^i,\gamma^j]_{\rm mat}/2$,
$T=\gamma^1\gamma^2\gamma^3$, $s_a=2$ for $a\le3$, $s_d=-1$ for
$d>3$. In orthonormal color coordinates the Hermitian Clifford generators
satisfy $\{\theta^A_\alpha,\theta^B_\beta\}=\delta^{AB}\delta_{\alpha\beta}$.
Use $\theta^A(w)=\sum_\alpha w_\alpha\theta^A_\alpha$ with complex
linear extension and $\theta(w)\cdot y=\sum_A\theta^A(w)y^A$.
The vacuum minimizing $i\theta^t T\theta/2$ is even. Creation vectors
have $Tw=-iw$ because the commutator with this quadratic operator
takes $\theta(w)$ to $i\theta(Tw)$. The fiber is the graded exterior
algebra of this eight-dimensional complex creation space tensored
at the one-particle level with $\g_\C$. Lift $L$ by the natural
exterior action fixing the empty vector. This includes reflections,
factor exchanges with the exterior sign, and every disconnected
stabilizer. No choice of a square root of a determinant is made.
Twisting this lift by a character of $\Gamma$ would twist the answer.

The spatial group $\Spn(3)\times\Spn(6)$ preserves $T$ and acts by
the same exterior convention. For both it and $K$ the infinitesimal
spin operators agree with the usual Clifford quadratics. They have
the same action on generators, and a scalar correction would give a
Lie algebra character of a semisimple algebra. In particular a
$2\pi$ rotation in any of the four chosen planes acts by parity.
All results include the zero algebra with its single even state.

For unit real $v$, $p_i=-i\nabla_i$, $h>0$ and $m\ge0$, put
\begin{align}
 C_{ij}&=[x_i,x_j],\qquad
 V(x)=\ip{x_1}{[x_2,x_3]},\qquad |sx|^2=\sum_i s_i^2|x_i|^2,\notag\\
 D_v&=\sum_i\theta(\gamma^i v)\cdot p_i
 -h\sum_{i<j}\theta(\gamma^{ij}v)\cdot C_{ij}
 +m\sum_i s_i\theta(\gamma^iTv)\cdot x_i, \label{eq:D}\\
 Q_{h,m}[f]&=\tfrac1{16}\sum_{\nu=1}^{16}\|D_{v_\nu}f\|^2 ,
 \qquad H=H(h,m)\text{ its physical form operator}. \notag
\end{align}
The $v_\nu$ form a real orthonormal basis. We use the linear
extension in $v$ throughout, with no normalization inserted for
complex $v$. Acting on functions, a rotation changes the argument by
its inverse. Write
\[
 S(F)=\tfrac14\sum F_{ij}\gamma^i\gamma^j,\qquad
 J(F)=p\cdot Fx+\tfrac i2\theta^t S(F)\theta,\qquad
 R(v)_{ij}=s_j v^t\gamma^i\gamma^j T v .
\]
The spatial action is $\exp(-itJ(F))$.

\claim{M1}{Squares, domains and confinement at positive mass}
Take $m>0$ until the end of Section~5. The differential identities also hold at zero mass.
On the physical smooth compact core,
\begin{align}
 D_v^2&=H+mJ(R(v)),\label{eq:sq}\\
 H&=\tfrac12 p^2+U_{h,m}+\tfrac i2\theta^t
 \left(\tfrac32 m T-h\sum_i\ad(x_i)\gamma^i\right)\theta,\label{eq:H}\\
 2U_{h,m}&=h^2\sum_{i<j}|C_{ij}|^2+m^2|sx|^2-12hm V(x)\notag\\
 &=\sum_{\rm cyclic}|h C_{ab}-2mx_c|^2
 +h^2\sum_{i<j,\ j>3}|C_{ij}|^2+m^2\sum_{d>3}|x_d|^2 .
 \label{eq:pot}
\end{align}
The averaged form \eqref{eq:H} holds on the entire ungauged space too.
The real charges are essentially self-adjoint on the compact smooth
core. At fixed positive parameters $H$ has compact resolvent, with
form norm locally uniformly equivalent to
\begin{equation}
 \|f\|+\|\nabla f\|+\||x|f\|+\||C| f\|,\qquad
 |C|^2=\sum_{i<j}|C_{ij}|^2 . \label{eq:graph}
\end{equation}

\sub{Algebra check}
Here is a reconstruction with the gauge term kept until cancellation.
The ordered gamma products of degrees zero through four form the
trace-orthogonal basis of all real $16$ by $16$ matrices. Conjugation by
one gamma gives vanishing trace for products of one to eight distinct
gammas, and the number of basis elements is $256$. For $\|v\|=1$,
\begin{align*}
 \sum_i\sym\big((\gamma^i v)(\gamma^{ij}v)^t\big)
  &=\tfrac12(v^t\gamma^jv)\id-\tfrac12\gamma^j,\\
 \sum_i s_i\skewp\big((\gamma^i v)(\gamma^i T v)^t\big)
  &=-\tfrac34 T-\tfrac12 S(R(v)).
\end{align*}
The projections $\sym,\skewp$ include the factor $1/2$. Pair the first
left side with a symmetric monomial $M=\gamma^I$ of rank $r=0,1,4$.
The pairing is $\big((-1)^r(9-2r)-1\big)v^t M\gamma^jv$ by moving
the summed gammas across $M$. For the second left side the pairing
with a skew monomial of rank two or three is
$-2(-1)^r(\sum_{i\in I}s_i)v^t MTv$.
This gives $-12$ for $M=T$, $-4R_{ij}$ for $\gamma^{ij}$, $i<j$,
and zero otherwise. In the rank-three case with one triplet index
the coefficient sum vanishes. In the other mixed rank-three cases
$MT$ is skew. The mixed blocks of $R$ vanish by the same transpose
test, and $R$ is skew.

The kinetic and mass squares are scalar by orthogonality of
$\gamma^i v$ and of $\gamma^i T v$ within their respective families.
The extra four-form in the bracket square contracts with the alternating
part of $\ip{[x_i,x_j]}{[x_k,x_l]}$, zero by invariance and Jacobi.
The bracket--mass term has the alternating coefficient
$(s_i+s_j+s_k)v^t\gamma^i\gamma^j\gamma^k T v$ for a fixed ordered triple
of distinct indices. Only $123$ contributes, with value $-6$.
The derivative of the mass multiplier gives $-im$ times the second
skew contraction between the two Clifford rows. Together with the
scalar first derivative $mp\cdot R(v)x$, this gives the mass spin
term and the full rotation in \eqref{eq:sq}.
Finally, writing $K_j=\ad(x_j)$, differentiation of the bracket in
color $A$ yields $(K_j)_{BA}\gamma^{ij}v$ in color $B$ after removing
$h$. Its contraction uses the first identity above because $K_j$
is skew. The kinetic--bracket terms are
\[
 -\tfrac{ih}{2}\theta^t K_j\gamma^j\theta
 + h(v^t\gamma^j v)
 \left(p\cdot K_j x+\tfrac i2\theta^t K_j\theta\right)
\]
with the $j$ sum understood. The parentheses annihilate equivariant
fields by the infinitesimal action, evaluated pointwise with generator
$x_j$. There is no derivative of $x_j$ left in this orbital term since
$[x_j,x_j]=0$. Off the physical space the term drops out upon spin
averaging. Both $R$ and $v^t\gamma^jv$ have zero spin average, proving
the asserted ungauged formula. These computations also apply at $m=0$.

\sub{Charge domains}
The principal symbol squares to $|\xi|^2/2$.
If $f,D_v f$ are distributionally in $L^2$, a compact cutoff removes
the smooth potential locally and the constant-symbol Fourier identity
gives $H^1_{\rm loc}$. Real scalar cutoffs obey
$\|[D_v,\chi](x)\|_{\rm op}=|\nabla\chi|/\sqrt2$. Cut off at infinity
with slope $O(1/R)$, then smooth on compact sets. This proves equality
of maximal and minimal domains and therefore self-adjointness.
Compact commuting groups can be averaged in the approximations,
also with character projections. A real squared partition of unity
has localization error $\frac12\sum |\nabla\chi|^2$ for $Q$.

\sub{A pointwise color estimate}
We use
\begin{equation}
              |V(x)|\le C_\g |C(x)|^{3/2} .                 \label{eq:class}
\end{equation}
First remove the center, which contributes to neither side. Induct on
the dimension of the semisimple part, the abelian case being immediate.
By homogeneity work on a unit annulus. Away from commuting tuples
the estimate is automatic on compact sets. At a nonzero commuting tuple
$q$ let $\Lfr=\bigcap_i\ker\ad q_i$, $\nfr=\Lfr^\perp$. This is a proper
subalgebra centralizer and an invariant complement, respectively.
In particular $[\Lfr,\nfr]\subset\nfr$.
In $\nfr^9$ let $N$ be the orthogonal complement to
$\{([w,q_i])_i:w\in\nfr\}$. The map
\[
 (t,b,z)\longmapsto e^{\ad t}(b+z),\qquad
 t\in\nfr,\quad b\in\Lfr^9,\quad z\in N ,
\]
is a smooth coordinate chart near $(0,q,0)$ by its differential.
The map $z\mapsto ([q_i,z_j]+[z_i,q_j])_{i<j}$ is injective on $N$.
Indeed on a joint complex eigenspace of the commuting skew maps
$\ad q_i$, with eigenvalues $ir_i$, its squared norm is
$|r|^2|z|^2-|r\cdot z|^2$. Here $r\ne0$ and $r\cdot z=0$ on $N$.
The $\nfr$ component of $C(b+z)$ therefore controls $|z|$ on a
small chart by absorption of $O((|b-q|+|z|)|z|)$. The $\Lfr$ component
gives $|C(b)|\le |C(x)|+C|z|^2$. Moreover
$V(b+z)-V(b)=O(|z|^2)$, since terms linear in $z$ vanish.
Apply induction on $\Lfr$ and shrink the chart if needed. Compactness
gives \eqref{eq:class}.

Thus $U_{h,m}\ge h^2 |C|^2/4 +m^2|sx|^2/2-C_\g m^4/h^2$ by Young's
inequality. At parameters in a compact positive rectangle the spin
multiplier is bounded by $C(1+|x|)$ in norm and can be absorbed.
This proves \eqref{eq:graph} and its converse follows from \eqref{eq:D}.
Truncation, smoothing and averaging give the asserted form core.
Rellich compactness on balls and the radius term give compact
resolvent. The constants here need not be bounded as $h\to\infty$.
For the large coupling limit we instead use the scaled estimate in KS3.

\section{Rotated squares before either coupling limit}

Use the generators $E_0,E_1,E_2,E_3$ of the $12,45,67,89$ planes
respectively with upper entry $+1$. In the spin representation
choose $u$ a real unit vector on the plane where all four gamma
bivectors agree. Its projector is the product of
$(1-\gamma^{12}\gamma^{ij})/2$ for $ij=45,67,89$.
The trace is two. Multiplying the four bivectors gives $\gamma^3$,
hence $\gamma^3 u=u$ and $Tu=\gamma^{12}u$.
Mixed bivectors have zero expectation against $Tu$ by orthogonality
of weight spaces. Direct substitution gives
\[
             R(u)=-2E_0+E_1+E_2+E_3 .
\]
Let $G$ be the connected subtorus with Lie algebra
$\{\sum t_i E_i:\sum t_i=0\}$. It fixes $u$ and commutes with $D_u$.
Write $(j,b_1,b_2,b_3)$ for a joint eigenvalue of the four $J(E_i)$.
All entries are integers on even states and half odd integers on odd
states by the central $2\pi$ rotations. Write
\[
  q_i=j-b_i,\qquad Q_\Sigma=q_1+q_2+q_3,\qquad
  \Delta=D_u^2=H+m(j-Q_\Sigma)
\]
on this full weight. The triple $q$ labels the restricted character
and $q=0$ is the $G$-fixed space. It is essential to distinguish a
full weight from a character. The former reduces $\Delta$, while
$D_u$ can change $j$.

\claim{M2}{Uniform gaps and the rotation-fixed space}
On any character, $\Delta$ has compact resolvent, its form domain
equals that of $H$ there, and
\begin{equation}
 H\le\tfrac32\Delta +m Q_\Sigma,\qquad \Delta\le16 H .     \label{eq:char}
\end{equation}
Let $s(q)=\min_{i<k}(q_i+q_k)$ and let $P_q$ be the harmonic
projection on that character. If $s(q)\le0$, then
\begin{equation}
 \Delta\ge 2m(1-P_q),\qquad
 \ker\Delta\subset\{j=0,\ {\rm even}\} .                 \label{eq:gap}
\end{equation}
The kernel is zero if $s(q)<0$. On the entire physical space
\begin{equation}
  \ker H=\ker(\Delta|_{q=0}),\qquad
  H\ge m(1-P_0),\qquad
  H|_{\rm odd}\ge 3m/2,                                \label{eq:fullgap}
\end{equation}
where $P_0$ is extended by zero. Every physical vacuum is a spatial
singlet. In particular on $G$-fixed states
$\|(1-P_0)f\|\le(2m)^{-1/2}\|D_u f\|$.

\sub{Proof}
The average of the squares with first sign flipped and unflipped
is $H+m\sum b_i=3\Delta-2H+2mQ_\Sigma$. The second bound in
\eqref{eq:char} follows by completing $u$ to a spin basis.
On the compact core $\Delta$ as a form is invariant under the full
torus by the square identity. The graph norm of $D_u$ is therefore
torus invariant. Its closure retains this invariance and each full
weight projection is contractive for the form. The core projections
and \eqref{eq:char} extend the shift equality to closed forms and
their operators on each full weight, proving compactness on each
character. This argument makes no compactness assertion about the
unrestricted real charge.

Independent first-plane reversal in $SO(3)$ and even numbers of
last-plane reversals in $SO(6)$ give eight inequalities
\begin{equation}
 H\ge m\left(2|j|+
 \max_{\epsilon_1\epsilon_2\epsilon_3=1}
             (-\epsilon_1 b_1-\epsilon_2 b_2-\epsilon_3 b_3)\right)
 \ge m(2|j|+\max_i|b_i|) .                              \label{eq:eight}
\end{equation}
For the second inequality fix one favorable sign and average over
the remaining two allowed patterns. More explicitly, comparing
$\Delta$ with the square having the opposite first sign gives
$\Delta\ge-4mj$. Comparing with the one having last signs $i,k$
reversed gives
\[
       \Delta\ge 2m(b_i+b_k)=m(4j-2q_i-2q_k).
\]
Consequently $\Delta\ge4m|j|$ for $s(q)\le0$. In particular $H\le 5\Delta/4$ on $q=0$. This rules out odd
zero modes and bounds odd $\Delta$ below by $2m$. At each positive
eigenvalue $\lambda$ of $\Delta$ the self-adjoint operator
$D_u/\sqrt\lambda$ is an odd unitary involution on its eigenspace,
which proves \eqref{eq:gap}. If $s(q)<0$, even $j=0$ has a
strict lower bound.
Equation \eqref{eq:eight} gives \eqref{eq:fullgap} on nonzero weights.
At zero weight $\Delta=H$ and \eqref{eq:gap} applies.
The rotation-invariant kernel of $H$ lies entirely at zero weight,
so every conjugate torus fixes it pointwise. This gives the singlet
claim. All inequalities were obtained at fixed parameters, with the
displayed gaps independent of rank and of $h$.

\sub{Parameter continuity}
For each $q$ the graph norms of $D_u$ are locally uniformly equivalent to
\eqref{eq:graph}, and its difference at two parameter pairs is bounded
in this norm by a constant times the parameter difference. The resolvent
identity at $i$ thus gives norm-resolvent continuity on each character.
In any symmetric bounded window about zero with endpoints off the
spectrum the total projection is locally norm continuous, preserving
parity and commuting with $\Gamma$. Nearby projections of distance
less than one identify these finite representations by restriction
and polar decomposition. Positive squared eigenvalues pair
equivariantly. Hence the signed representation of $\ker\Delta$ is
constant for each fixed $q$. For $s(q)\le0$ this is the actual
representation by \eqref{eq:gap}. The index is the Fredholm index
of $D_u$ from the even to the odd part, with its graph domain.
Compact resolvent gives closed range and finite kernel and cokernel.

\section{Every well and its stabilizer}

By $y=\sqrt m\,x$, $H(h,m)$ is unitarily equivalent to
$mH(hm^{-3/2},1)$, compatibly with the groups and the charge squared.
Set $m=1$ until the scale is restored. Let $Z=\{U_{1,1}=0\}$.
Its points are
\[
 a=(2\rho_1,2\rho_2,2\rho_3,0,\ldots,0),\qquad
 [\rho_i,\rho_j]=\epsilon_{ijk}\rho_k \quad (i,j\le3).
\]
Thus $\rho$ is a homomorphism from the real $\su(2)$ with this basis.
The zero homomorphism is included. Write $K_\rho$ and $L_\rho$ for
the pointwise stabilizers of $\rho$ in $K$ and $L$.
Use the complex decomposition
\begin{equation}
          \g_\C=\bigoplus_{\ell\in\frac12\Z_{\ge0}}
           V_\ell\otimes E_\ell,
     \qquad E_\ell=\operatorname{Hom}_{\su(2)}(V_\ell,\g_\C), \label{eq:cg}
\end{equation}
where $V_\ell$ has spin $\ell$. All sums for one $\rho$ are finite.
This uses the integrated action of $SU(2)$ generated by $\ad\rho$.

\claim{M3}{Normal oscillator and disconnected stabilizers}
$Z/K$ is finite. At each orbit the Hessian is positive on the
orthogonal normal space $S_a$ to the orbit. The normal Hamiltonian
on $L^2(S_a)\otimes\F$ has one even zero line and every other energy
is at least one. This line is trivial under $L_\rho$ and under the
compensated spatial rotations. In particular it survives the entire
$K_\rho$ projection.

\sub{Derivation of the modes}
The normal Hamiltonian is the Euclidean oscillator given by the
quadratic Taylor term of $U_{1,1}$ at $a$ and the constant fermion
operator there. On $V_\ell\otimes V_s$ write
$B_s=\sum_{i=1}^3\ad(\rho_i)L_i^{(s)}$ with skew spin generators
satisfying $[L_i,L_j]=\epsilon_{ijk}L_k$. The total Casimir on spin
$k$ gives
\[
        B_s=\tfrac12\big(\ell(\ell+1)+s(s+1)-k(k+1)\big) .
\]
The spins range in unit steps from $|\ell-s|$ to $\ell+s$.
For the triplet $L_i^{(1)}e_j=\epsilon_{ijk}e_k$.
Differentiating the cyclic square map in \eqref{eq:pot} gives
$2(B_1-1)$, hence frequencies $2|B_1-1|$. The spin-$\ell$
branch is absent at $\ell=0$ and is exactly the tangent for
$\ell>0$. Indeed $w\mapsto([w,\rho_i])_{i=1}^3$ injects each
nontrivial copy into the null space by equivariance, with precisely
its dimension. For the sextet, the squared frequency is
$1+4\ell(\ell+1)$. This leaves no other zero directions.
Since \eqref{eq:class} bounds $Z$ and $Z$ is closed, it is compact.
Each compact orbit has a small normal tube in which Taylor expansion
excludes all other zeros. The quotient is consequently compact
discrete and finite.

For the fermions $L_i^{(1/2)}=-T\gamma^i/2$, with the commutator
and Casimir of spin $1/2$. The skew matrix in \eqref{eq:H} is
$T(3/2-4 B_{1/2})$ at the well. It preserves the polarization.
Each $T=-i$ creation spinor contributes a spin $1/2$ with multiplicity
four before coupling to color. Its signed energy is $3/2-4 B_{1/2}$.
Fill the negative branch and use holes thereafter. Per multiplicity
in $E_\ell$ the counts are
\begin{center}
\begin{tabular}{lccc}
\hline
Mode & Spatial spin & Positive cost & Number\\ \hline
Upper triplet & $\ell+1$ & $2\ell+2$ & $2\ell+3$\\
Lower triplet, $\ell\ge1$ & $\ell-1$ & $2\ell$ & $2\ell-1$\\
Sextet & $\ell$ & $2\ell+1$ & $6(2\ell+1)$\\
Upper fermion & $\ell+1/2$ & $2\ell+3/2$ & $4(2\ell+2)$\\
Hole, $\ell>0$ & $\ell-1/2$ & $2\ell+1/2$ & $4(2\ell)$\\ \hline
\end{tabular}
\end{center}
For bosons these are dimensions after complexifying the real normal
space. For fermions they count complex occupation modes.
The Clifford quadratic of a mode of signed energy $e$ is
$e(n-1/2)$. This follows from its commutator with the creation operator
and its zero trace. The bosonic zero point is $16\ell^2+16\ell+6$
per multiplicity, canceled by the filled fermionic minimum.
The table includes the edge cases $\ell=0,1/2$ with the indicated
omissions. A unique product of a positive Gaussian and a filled line
remains.

\sub{Why no component character appears}
The complex bilinear extension of the color metric is nondegenerate,
$SU(2)$-invariant and preserved by $L_\rho$. Distinct isotypic
summands are orthogonal because every $V_\ell$ is self-dual.
On one summand the metric is the product of the unique invariant
bilinear form on $V_\ell$ up to scale and a nondegenerate form on
$E_\ell$. The latter is symmetric for integral $\ell$ and alternating
for strictly half-integral $\ell$. Every $g\in L_\rho$ preserves
it, so $\det(g|_{E_\ell})^2=1$. The filled determinant is
\[
       \prod_{\ell>0}(\det(g|_{E_\ell}))^{4(2\ell)}=1 .
\]
Its total degree is even. This proof covers a color reflection on a
multiplicity space and permutations of entire isomorphic factors.
The unique positive Gaussian transforms as a scalar with the
ordinary Euclidean density. A triplet rotation is compensated at
$a$ by the integrated inner $SU(2)$ of $\rho$, giving the diagonal
spin used in the table. This action and the sextet spin group are
connected semisimple and preserve the vacuum line, hence act trivially
on it. Possible central ambiguities in the compensator act by
$K_\rho$ and disappear on invariant sections. We never assume that
$K_\rho$ is connected.

\section{Localization with bounded energies}

Let $H^{\rm n}_a$ denote the normal Hamiltonian above. Set
\[
 \HH^{\rm n}=\bigoplus_{[a]\in Z/K}
      (L^2(S_a)\otimes\F)^{K_\rho},
 \qquad H^{\rm n}=\bigoplus_{[a]} H^{\rm n}_a\big|_{\rm inv}.
\]
Group elements taking one representative to another act by transport
and a compensating $K$ element. Different choices differ by the
stabilizer. The transport on this sum is an honest action of $\Gamma$
and the spatial groups. A negative determinant on a normal space
does not change the positive volume measure.

\claim{M4}{Equivariant convergence of finite bands}
For any real $\Lambda>0$ outside the spectrum of $H^{\rm n}$, the
physical spectral space of $H(h,1)$ below $\Lambda$ has the same
$\Gamma$, spatial and parity representation as that of $H^{\rm n}$
below $\Lambda$ for all sufficiently small $h>0$. The statement
holds separately for all such fixed endpoints, with no assertion
for a growing endpoint. The normal vacuum space lifted with a
symmetric cutoff has projection distance $O(h)$ from the exact
vacuum space.

\sub{Tubes and form bounds}
By the normal Hessian, compactness, and quadratic growth at infinity,
$U_{1,1}\ge c\dist(x,Z)^2$. The exact scaling
$U_{h,1}=h^{-2}U_{1,1}(hx)$ and
$h|x|\le \max_Z|a|+h\,d_h$ with
$d_h=\dist(x,h^{-1}Z)$ yield
\[
 Q_{h,1}[f]\ge\tfrac12\|\nabla f\|^2+c'\|d_h f\|^2-C\|f\|^2,
                \qquad 0<h\le1 .
\]
Here and below constants may depend on the fixed metric algebra.
Take $R=h^{-1/3}$. For small $h$ the orbit tubes of radii $2R$
are disjoint. In a tube use $x=k(a/h+z)$, $z\in S_a$,
$|z|\le2R$, with the associated identification by $K_\rho$.
Using normalized invariant measure on the orbit, the density is
$h^{-d_a}J_a(hz)$ relative to orbit measure times $dz$, with
$d_a=\dim Ka$ and $J_a$ smooth positive near zero. To see this,
use an orthogonal complement to the stabilizer in the Lie algebra
of $K$. The tangent columns have the form
$h^{-1}(w a+h w z)$ and the normal columns are unchanged.
Their determinant gives the formula and its invariance. In particular
$|\nabla_z\log J_a(hz)|\le C h$.
A physical field in the tube is represented isometrically by
\[
         u(z)=h^{-d_a/2} J_a(hz)^{1/2} f(a/h+z)
\]
on the stabilizer-invariant slice, using the equivariant realization
for general $L^2$ sections. This formula is independent of pointwise
restriction to a null set by the associated-bundle integration rule.
It intertwines the compensated rotations and normalizer transports.

The ambient gradient controls the normal gradient at each fixed $k$.
After the density change the latter becomes
$\nabla_z u-\tfrac12(\nabla_z\log J_a(hz))u$.
For an upper bound the extra tangential gradient is bounded by
$C h(|u|+|z||\nabla u|+h|z||u|)$ in these norms. In fact
differentiating along $w$ gives the bounded fiber matrix applied
to the section. Subtract the normal derivative along the normal
component of $wz$. The remaining tangent columns have inverse
bounded by $C h$ on this tube. These computations can first be
made on smooth equivariant sections and extended by approximation.

The Taylor error in the potential plus the spin term is bounded
pointwise by
\[
 C(h|z|^3+h^2|z|^4+h|z|)\le C hR(1+|z|^2) .
\]
Positive normal frequencies control $\|\nabla u\|^2+\||z|u\|^2$
by $C(Q^{\rm n}_a[u]+\|u\|^2)$, where $Q^{\rm n}_a$ is the
normal form. For a section supported in the tube and extended by
zero on the normal space this proves
\begin{equation}
 |Q_{h,1}[f]-Q^{\rm n}_a[u]|
   \le C hR (Q^{\rm n}_a[u]+\|u\|^2) .                    \label{eq:tube}
\end{equation}
One may first use supports strictly inside the tube. The estimate
also applies to the cutoffs below by taking a slightly larger tube.

\sub{Two injections}
Localize with a smooth real squared partition consisting of cutoffs
one within $R$ of each orbit and zero beyond $2R$, and an exterior
cutoff supported where $d_h\ge R$. Sine and cosine profiles give
derivatives $O(R^{-1})$ and preserve the symmetries. Flatten the
interior pieces as above and project their sum to
$\id_{[0,\Lambda)}(H^{\rm n})$. On the physical spectral subspace
below $\Lambda$ this map is injective for small $h$. Otherwise,
on a unit vector in its kernel all interior normal energies are
bounded below by the next spectral value strictly above $\Lambda$
times their squared norms. If the upper normal subspace is empty,
the interior pieces vanish. The exterior energy is at least
$c'R^2-C$ per squared norm. Equation \eqref{eq:tube} and the
localization error $O(R^{-2})$ then force energy above $\Lambda$.
All errors vanish because $hR=R^{-2}=h^{2/3}$.

Conversely take the finite normal spectral space below $\Lambda$,
multiply each section by the corresponding radial cutoff, undo the
density and extend equivariantly. The resulting map is asymptotically
isometric. All normal eigenvectors here are finite sums of
polynomials times the oscillator Gaussian with constant spinors,
so their cutoff errors vanish in the normal form norm uniformly
on the finite unit sphere. Equation \eqref{eq:tube} gives Rayleigh
quotients strictly below $\Lambda$ for small $h$, including all
linear combinations. Projection to the physical spectral subspace
below $\Lambda$ is injective. Both maps are equivariant. Finite
dimension now gives the asserted representation equality.

For the last estimate take just the normal vacua. The terms linear
in $h$ in the Taylor errors are cubic and linear in $z$, respectively,
and integrate to zero by reflection on the symmetric cutoff.
The squared tangent contribution is $O(h^2)$ by the Gaussian moments.
The normal density derivative cross term is $O(h^2)$ as well, by
integrating $(\nabla\log J_a(hz))\cdot\nabla |u|^2$ by parts.
The derivative of the cutoff is already included in $u$.
All cutoff-tail errors decay exponentially in $R^2$. Thus the
physical energy of the normalized lifted span is $O(h^2)$.
By \eqref{eq:fullgap} its component perpendicular to the exact
vacua is $O(h)$ in norm. Equal dimensions by the first assertion
with $0<\Lambda<1$ give the same bound on the difference of
orthogonal projections, by the singular values of the overlap.

\claim{M5}{The equivariant index is an unsigned physical count}
With $\mathcal R=\operatorname{Hom}(\su(2),\g)/K$, for every $h,m>0$,
\begin{equation}
 \ker H(h,m)\ \simeq_\Gamma\
 \ker D_u(h,m)\big|_{q=0}\ \simeq_\Gamma\ \C[\mathcal R],
 \qquad
 \operatorname{ind}_\Gamma(D_u^+|_{q=0})=\C[\mathcal R].     \label{eq:main}
\end{equation}
The trace at $g\in\Gamma$ is the number of classes fixed by $g$.
For small $h$ at unit mass M4 identifies the kernel with the normal
vacua. By M3 the group permutes lines with trivial stabilizer action,
which is exactly the permutation representation. A choice of unit
vector in one line per $\Gamma$-orbit and transport over that orbit
exhibits it. The positive-parameter continuity and parity argument
of M2 now prove \eqref{eq:main}. The center carries an independent
oscillator with its one even vacuum, fixed by the full orthogonal
group of that center. For any extra compact group acting through
$\Gamma$, taking its invariant part gives one state per orbit on
$\mathcal R$. A selected isotypic sector is obtained by the ordinary
multiplicity projection instead. The representation isomorphism
alone does not identify individual states along an arbitrary
evolution of a degenerate eigenspace.

\section{The flat charge and its domain}
\claim{G1}{Conventions at zero mass}
Write $d=\dim\g$ and $\mathcal S_d$ for the Clifford module $\F$. From now on write $G_0=K$ for the inner group, $G$ for the metric automorphism group and $\Pi=G/G_0=\Gamma$. The symbol $L$ will be a length. Use $\theta_b(v)$ for contraction with a spin vector $b$ and a color vector $v$, equivalently $\theta_v(b)$. For an infinitesimal orthogonal color action $A$ write
\[
 \rho(A)=\tfrac12\sum_{a,B,C}A_{BC}\theta_{aB}\theta_{aC},
 \qquad [\rho(A),\theta_a(v)]=\theta_a(Av).
\]
Write $D_u=D_u(1,0)$ and $H=H(1,0)$. With a subscript on a Clifford matrix understood as a Euclidean index, the conventions coincide with \eqref{eq:D}.
\paragraph{Square and sign.}
With $z_i=\gamma_i u$ and $h_i=u^t\gamma_i u$, the $z_i$ are orthonormal. A check of $|h|=1$ uses the real Clifford block model given by the eight off-diagonal blocks $A_1,\ldots,A_7,I$ and the diagonal ninth matrix $\operatorname{diag}(I,-I)$. For $u=(a,b)$, $h_9=|a|^2-|b|^2$ and the first eight entries are twice the scalar products of $a$ with $A_1 b,\ldots,A_7 b,b$. Here the $A_i$ are the real skew matrices of left multiplication by the seven imaginary octonion units. One can flip one generator to set the volume sign. These eight vectors are orthogonal and have length $|b|$. Thus $|h|^2=(|a|^2+|b|^2)^2$ including $b=0$. The projection of $u$ onto the span of the $z_i$ is therefore $u$, so $\gamma(h)u=u$. The other eight directions $\gamma(t)u$ for $t\perp h$ make up the negative eigenspace of $\gamma(h)$. Consequently
\begin{equation}\label{eq:jspin}\begin{aligned}
 P_z&=uu^t+\tfrac12(1-\gamma(h)),\\
 2\operatorname{sym}\sum_{i\ne j}z_i(\gamma_i\gamma_j u)^t
 &= z_j u^t+u z_j^t-\{P_z,\gamma_j\}=h_j-\gamma_j .\end{aligned}
\end{equation}
In $i D_u^2$ the first-order coefficient from the mixed terms is $+\sum_j h_j\,\partial_{[x_j,x]}$. The differentiated bracket has
$\partial_{iA}[x_i,x_j]=-(\ad x_j)e_A$.
Its spin-scalar contraction contributes $-\sum h_j\rho(\ad x_j)$. The remainder is the same for every real unit $u$. In the multiplication square, terms sharing one index vanish by skewness, and terms with four distinct indices cancel by
\[
 ([x_i,x_j],[x_k,x_l])-([x_i,x_k],[x_j,x_l])
                       +([x_i,x_l],[x_j,x_k])=0 .
\]
Thus the only label-dependent term vanishes on physical fields. The flat square has kinetic and bracket terms $-\Delta/2+\sum_{i<j}|[x_i,x_j]|^2/2$ and a linear Hermitian spin coefficient. Polarization gives $\{D_u,D_v\}=2(u,v)H$ as differential expressions on equivariants. In particular one must retain the angular term before taking a normal slice on which only a subgroup is imposed.

\paragraph{Closures.}
Each real charge has constant elliptic kinetic symbol, smooth matrix multiplication and bounded commutator with a compact radial cutoff of size $O(R^{-1})$ at radius $R$. For a deficiency vector, local ellipticity gives $H^1_{\rm loc}$. Taking the imaginary part after multiplication by the square of the cutoff proves that its norm within radius $R$ tends to zero. Compact-group averaging gives the same closure on equivariants. For the square, a weak solution of $(1+D_u^2)f=0$ in $L^2$ is $H^2_{\rm loc}$, and testing by $\chi_R^2 f$ and absorbing the first-order cross term gives
\[
 \|\chi_R f\|^2+\tfrac12\|\chi_R D_u f\|^2\le C R^{-2}\|f\|^2 .
\]
Thus the common square closes uniquely on the compact core. These facts justify using functional calculus of $D_u$ on a flat spectral band of $H$. They do not identify the graph domains of the different massive charges. A nonnormalizable local solution is always treated distributionally before applying cutoffs.

\claim{G2}{Normal variables and the leading transverse operator}
Choose a Cartan space $\mathfrak t$, $r=\dim\mathfrak t$,
and write $\mathfrak m=\mathfrak t^\perp$,
$D=d-r$. Here and in G3--G4 take the nonzero semisimple case. Write $T$ for the inner torus in this construction and use
$\mathcal W=N_{G_0}(\mathfrak t)/T$. We retain the outer automorphisms as symmetries. The pointwise
stabilizer of the Cartan is $T$ since its elements
act by phases on all complex root lines, with the
simple-root phases realizable by the torus and the
others determined by brackets. This uses the standard
compact root structure theorem. Hence $\mathcal W$
is finite and faithful. Work on
\[
    B=\{q\in\mathfrak t^9:\ \alpha(q)\ne0
       \text{ for all roots, and }
        wq\ne q\text{ for every }1\ne w\in\mathcal W\},
\]
where $\alpha(q)$ is a nine-vector. The excluded union
is finite of codimension at least nine. In particular
$B$ is dense, connected and simply connected by general position applied to paths and filling disks. Every commuting tuple
is conjugate into $\mathfrak t^9$, since the connected
group generated by its entries has compact connected
abelian closure in the inner group.

For each positive root $\alpha$, use an oriented real
two-plane with orthogonal complex structure $J_\alpha$
so $\operatorname{ad} q_i=\alpha(q_i) J_\alpha$
on this plane. Write $v_\alpha=\alpha(q)$,
$\omega_\alpha=|v_\alpha|$. At $q\in B$ let
\[
   \mathcal N_q=\{z\in\mathfrak m^9:
                            \sum_i[q_i,z_i]=0\}.
\]
This is the orthogonal complement of the Cartan
and the orbit directions. On each root plane it is
the tensor product of $v_\alpha^\perp$ with that plane.
Thus there are sixteen real normal coordinates per
positive root. Use the normal variables
\begin{equation}
      x=g(L q+L^{-1/2}z),\qquad
             \eta=L^{-3/2},\qquad z\in\mathcal N_q .
                                                        \label{eq:gtube}
\end{equation}
One divides the parametrization by the natural
$N_{G_0}(\mathfrak t)$ identifications. The residual
condition on the fields in a Cartan patch is torus
equivariance in $z$ and spin. The orbit part is a
smooth tube on compact interiors of $B$ for
$\eta|z|$ small. Indeed the commuting submanifold
is the image of $G_0\times_{N_{G_0}(\mathfrak t)} B$.
The derivative on the orbit is injective modulo the
torus by the root condition and is orthogonal to
the Cartan. Uniqueness up to the normalizer follows
from the common centralizer. The inverse is continuous
locally by taking subsequences in the compact group
and bounded Cartan coordinates. The tubular neighborhood
theorem on this embedded submanifold now applies.
One may use a positive smooth invariant tube radius
depending on $q$, shrinking on an exhaustion and
averaging a smooth minorant. This makes all subsequent
identifications global on $B$ with local uniform bounds.

Remove the angular Haar variable and use product measure
$dq\,dz$ after multiplying the fields by the square
root of the Jacobian, including a constant normalization
for the angular volume and finite copies. In these
coordinates the Jacobian up to that constant is
\begin{equation}
  L^{9r+D-4D}\, j(q)\,h_\eta(q,z),\qquad
      j(q)=\prod_{\alpha>0}\omega_\alpha^2,\qquad
      h_\eta=1+O(\eta |z|).
                                                       \label{eq:gdet}
\end{equation}
Indeed the two orbit directions for each root have
lengths $\omega_\alpha$ at scale one and the $8D$
normal lengths scale by $L^{-1/2}$. The remaining
determinant is computed below. Angular differentiation
of the equivariance formula in direction $w\in\mathfrak m$
acts by $\rho(\operatorname{ad}w)$ on the spin factor of G1. No derivative of the finite action occurs.

\paragraph{Fast charge.}
For a fixed real unit $u$ write
$\Theta(v)=\sum_i\theta_{\gamma_i u}(v_i)$ on
tuple directions. With $N_p$ a local orthonormal normal
frame, normal coordinates $z^p$, and $z=\sum_p N_p z^p$,
the leading term in $L D_u$ is $\eta^{-1}\mathcal Q$,
where
\begin{align}
 \mathcal Q={}&-i\sum_p\Theta(N_p)\partial_{z^p}\nonumber\\
     &-\sum_{i<j}\theta_{\gamma_i\gamma_j u}
        \big([q_i,z_j]+[z_i,q_j]\big).                 \label{eq:gfast}
\end{align}
On torus-equivariant tests its square is
\begin{equation}
 \mathcal H_f=
    \sum_{\alpha>0}\left\{
       -\tfrac12\Delta_{z^\alpha}
       +\tfrac12\omega_\alpha^2 |z^\alpha|^2
       +b_\alpha^\dagger\gamma(v_\alpha)b_\alpha\right\}.
                                                       \label{eq:gosc}
\end{equation}
Here in an oriented orthonormal root pair $e_\alpha,
f_\alpha=J_\alpha e_\alpha$ write
$b_{\alpha a}=(\theta_{a,e_\alpha}
                   +i\theta_{a,f_\alpha})/\sqrt2$
and contract the spin indices in the displayed product.
This formula can be checked by taking the leading
coefficient of the exact square $L^2 H$ on a compact
patch. The normal kinetic term has identity metric
there. For the potential the sum of the squares of
$v_i z_j-v_j z_i$ over $i<j$ is $\omega^2|z|^2$
on the normal plane. By G1 the linear term for one
root is
$i\sum_{ab}\gamma(v)_{ab}\theta_{a,e}\theta_{b,f}$,
equal to the displayed occupation form since
$\operatorname{tr}\gamma(v)=0$ and $\gamma(v)$ is
real symmetric. Torus-invariant normal tests extend
to equivariant angular fields using a patch disjoint
from the other finite images. Thus the leading square
identity holds on all these tests. Equivalently, the
extra flat-space gauge terms vanish before the leading
coefficient is read. We do not square an expression
on unrestricted noninvariant normal spinors.

\paragraph{Vacuum.}
Use the Cartan spin module $\mathcal S_r$ as a first
tensor factor, with the complementary Clifford
operators carrying its grading. Each oscillator gives
zero-point energy $8\omega_\alpha$ and $\gamma(v_\alpha)$
has eight positive and eight negative eigenvalues
of modulus $\omega_\alpha$. Fill all the negative
ones. This gives the unique fast line at zero, with
a normalized positive Gaussian and the determinant of
the negative eigenspace in the fixed occupation basis.
It is torus-invariant because the spin rotation of one plane
has generator $i(\sum_a b_a^\dagger b_a-8)$ with this
orientation, and the Gaussian is invariant. The next
energies are at least $\min_\alpha\omega_\alpha$.
The factor $\mathcal S_r$ is unrestricted.
The oscillator spectral assertions follow by tensor
Hermite functions and diagonalizing the occupation
matrices. In particular on invariant polynomial
Gaussians $\mathcal Q$ kills the vacuum and is invertible
on the orthogonal complement with inverse
$\mathcal Q\mathcal H_f^{-1}$. This follows by symmetry,
the square identity and finite energy eigenspaces
on the fast factors, without a choice of extension
at a collision.

Local real orthonormal frames of the negative eigenspaces
give real normalized exterior vectors. Their determinant
transitions are locally constant signs. As $B$ is simply
connected, the product with the Gaussian has a global
smooth unit frame $\chi_q$ with
$\langle\chi_q,\partial\chi_q\rangle=0$ in every
orthonormal normal trivialization. Indeed the Gaussian
is real and normalized and the exterior vectors are
real in the fixed complex occupation basis. Changes
of normal coordinates are orthogonal and give zero
diagonal derivative on the Gaussian. Normalizer elements
carry the vacuum frame to itself up to constant phases
after the Cartan spin action has been separated. For
precision, the color lift on $\mathcal S_d$ factors as
the two exterior lifts on Cartan and perpendicular
copies since it preserves this splitting. The fixed
perpendicular lift and the natural normal-coordinate
identification preserve the vacuum connection, so
the phase has zero differential. The torus acts
trivially there. The Cartan lift and this phase therefore give a constant action of $\mathcal W$ on the Cartan spin factor. We denote the equivariant Cartan space by $\mathcal H_c$. We write $\mathcal H$ for the physical Hilbert space.
\section{Projection of a charge at the inverse length scale}
\label{sec:gproject}
\claim{G3}{The order-one term and the orbit cancellation}
Use the notation of G2. The isometric injection of
the vacuum at $q$ before a tube cutoff is denoted by
$\mathcal J f=f(q)\chi_q$ in product measure. Put
$P_{\rm vac}=\mathcal J\mathcal J^*$ there. On smooth functions
of compact Cartan support in $B$ times polynomial
Gaussians the charge expansion is
\begin{equation}
    L D_u=\eta^{-1}\mathcal Q+\mathcal R+O(\eta),
   \qquad \mathcal J^*\mathcal R\mathcal J=d_u,\quad
   d_u=-i\sum_{i,h}\theta_h(\gamma_i u)\partial_{q_{ih}},
                                                       \label{eq:gR}
\end{equation}
where $h$ ranges over an orthonormal Cartan basis.
The error is in norm on each indicated test after
a smooth tube cutoff, uniformly on compact supports
with bounded polynomial degree and coefficient
derivatives. The assertion about $\mathcal R$ includes
all multiplicative terms. It is stronger than a
vanishing physical error without the factor $L$.

\paragraph{Derivative formula.}
Take the unit tangent columns
\[
             T_I=v_I+[w_I,q].
\]
They consist of the Cartesian Cartan directions $v_I$
with $w_I=0$ and the orbit directions with $v_I=0$,
$w_I=e_\alpha/\omega_\alpha$ or
$f_\alpha/\omega_\alpha$. Let $T,N$ be the isometries
with tangent and normal columns. Use tangent vectors
in $G_0/T$ at the representative given by
$g\exp(tw_I)$, so $w_I$ acts on $z$ as well as on $q$.
For the coordinate vector $\zeta=(z^p)$ of $z$, define
the columns
\[
      B_I=(\partial_{v_I}N)\zeta+[w_I,z].
\]
The differential of $q+\eta N\zeta$ including the orbit
has columns $T+\eta B$ and $\eta N$, in the indicated
unit tangent frame at zero normal displacement. Thus
$h_\eta=\det(I+\eta T^tB)$ in \eqref{eq:gdet}, positive
inside a sufficiently small tube. For a variation $Z$
of the scaled tuple in the moving frame, the base and
normal coefficients of the inverse are
\begin{align}
 a&=(I+\eta T^t B)^{-1}T^t Z,\nonumber\\
 \dot\zeta&=\eta^{-1}N^tZ-N^t B a .                    \label{eq:ginverse}
\end{align}
These are pointwise directional derivatives of a
field. The coefficients are on the left, so no
derivative of the chosen unit orbit columns is added.
In a product with the group at fixed $q$, the spin
derivative is $\rho(\operatorname{ad}w_I)$ by
equivariance. One may compute at the identity in the
group. At other representatives the Clifford change
of frame is the prescribed color action.

Put $h_1=\operatorname{tr}(T^tB)$, the coefficient
linear in $\eta$ in $h_\eta$.
In product measure \eqref{eq:ginverse} gives
\begin{align}
 \mathcal R={}&-i\sum_I\Theta(T_I)\left(
    \partial_{v_I}+\rho(\operatorname{ad}w_I)
       -(N^t B_I)\cdot\partial_\zeta
       -\tfrac12\partial_{v_I}\log j
      \right)\nonumber\\
 &+\tfrac i2\sum_p\Theta(N_p)\partial_{\zeta_p}h_1
       -\sum_{i<j}\theta_{\gamma_i\gamma_j u}([z_i,z_j]).
                                                       \label{eq:graw}
\end{align}
Here a derivative in a zero direction vanishes.
The second line comes from the derivative of the
normal Jacobian factor and the square in the
interaction. The terms left out of \eqref{eq:gR}
are bounded by $\eta$ times a polynomial in
$|\zeta|$ multiplying the test and its first
derivatives on compact Cartan interiors. Indeed the
inverse tangent block is uniformly bounded on the
shrunken tube, its error from the identity is
$O(\eta|\zeta|)$, the tangential derivatives of
$\log h_\eta$ are of the same size and the normal
derivative divided by $\eta$ has error
$O(\eta|\zeta|)$ from the first determinant term.
Choose an invariant cutoff equal to one on a smaller
tube and supported strictly inside the tube. All
cutoff derivative errors decay faster than every
power on our tests since $|\zeta|\ge c/\eta$ there
and the frequencies on the compact set have a positive
lower bound. This proves the stated remainder estimate.

\paragraph{Projection of the individual terms.}
Every single perpendicular Clifford letter has zero
expectation by fast fermion parity. In the last term
of \eqref{eq:graw} the Gaussian expectation of
$[z_i,z_j]$ vanishes because the covariance in a root pair
is scalar in its two color directions, with no
cross terms between roots. The normal connection
$N^t B_I$ is a skew matrix applied to $\zeta$,
by orthonormality for Cartan motion and skewness
for orbital motion. Its derivative on the Gaussian
has zero integral against the Gaussian, by divergence
zero and reality. The other base derivative on
the vacuum has zero diagonal by G2. Thus the
remaining possible correction is
\[
 \mathcal J^*
 \sum_{I\ {\rm orbit}}\Theta(T_I)\rho(\operatorname{ad}w_I)
 \mathcal J
            -\tfrac12\sum_{i,h}\theta_h(\gamma_i u)
                                 \partial_{q_{ih}}\log j .
\]

For one root and one choice $w=e_\alpha/\omega_\alpha$
or $f_\alpha/\omega_\alpha$, set $v=v_\alpha$,
$\omega=\omega_\alpha$. Then
\[
        T_{Ii}=-v_i J_\alpha w,\qquad
                  [w,h]=-\alpha(h)J_\alpha w .
\]
In $\rho$ only the part with one Cartan and one
perpendicular letter contributes, since $\Theta(T_I)$
is perpendicular. In the order perpendicular then
Cartan this part is
$\sum_{a,h}\theta_a([w,h])\theta_{a,h}$, by G1.
The two perpendicular letters in the contraction
have the \emph{same} unit color direction up to real
factors. In that direction the two-point function
is $\delta_{ab}/2$. Indeed in the fixed pair occupation
basis the occupied projection is real symmetric, so
the antisymmetric part for two $e_\alpha$ letters
or two $f_\alpha$ letters vanishes. The symmetric part
is the Clifford relation. The product of the two
perpendicular letters is even and introduces no
Cartan grading sign. This gives for this one $w$
\[
         \frac12\sum_{i,h}
           \frac{v_i\alpha(h)}{\omega^2}\theta_h(\gamma_i u).
\]
Sum the two $w$'s and the roots to get exactly
$\frac12\sum_{i,h}\theta_h(\gamma_i u)
\partial_{q_{ih}}\log j$. This cancels the density
term. Discarding angular motion but keeping the
Jacobian would have given a spurious drift of
order one in the scaled charge. This proves
\eqref{eq:gR}.

\claim{G4}{Strong transfer, with a first correction}
On $\mathcal H_c$ the operator $d_u$ is the restriction
of the constant Euclidean free charge, with
$h_c=d_u^2=-\Delta_q/2$. A core consists of smooth
compact equivariant tests supported in $B$. Indeed
the finite group acts by constant spin changes
intertwining the symbol and by constant multiplicity
operations. The removed linear spaces have codimension
at least nine, so the $H^1$ cutoff argument for a compact test has squared derivative cost $O(\varepsilon^7)$ at distance $\varepsilon$ from the excluded sets. Average the approximants over the finite group. The square is
the ordinary free square by restriction of the
self-adjoint operator, with no boundary condition
added on those spaces.

Define $J_L:\mathcal H_c\to\mathcal H$ by the tube
and density convention of G2 using $\mathcal J$ and
the cutoff of G3, between zero and one, extending
by zero. Then $\|J_L\|\le1$ and $J_L^*J_L\to I$
strongly by dominated convergence. On the stated
Cartan core let
\[
        g_f=-(\mathcal Q\mathcal H_f^{-1})(1-P_{\rm vac})
                                       \mathcal R\mathcal J f .
\]
This is a smooth polynomial Gaussian on compact
interiors. To see this without an eigenvector choice at
energy crossings, tensor the finite oscillator levels
through the maximum polynomial degree in each root
and all fast spin states. In smooth local frames this
is a finite matrix problem. The positive inverse on
the complement of the vacuum is smooth by adding
the vacuum projection before inversion and subtracting
it afterwards. Application of the linear fast charge
adds at most one degree. Use finite multiplicity
columns first, then the uniform bounds for the identity
on the multiplicity. All data descend under the torus
and the normalizer, since the coefficients are
obtained from equivariant operators and the connection
used in G3 is the one from the actual tube change of
variables.

Apply the tube identification to $\mathcal J f+\eta g_f$
with the same cutoff, obtaining a vector $u_L$ in
the domain of the physical charge. It is a smooth
compact equivariant field on the full ambient space,
with the stated graph approximation also for Hilbert
multiplicities. Equations \eqref{eq:gosc} and
\eqref{eq:gR} give
\begin{equation}
    \|u_L-J_L f\|+\|L D_u u_L-J_L d_u f\|=O_f(\eta).
                                                       \label{eq:glift}
\end{equation}
The correction removes the perpendicular output of
order one, which cannot be dropped in this estimate.

For $s=\pm i$ this implies
\[
      \big((L D_u-s)^{-1}J_L-J_L(d_u-s)^{-1}\big)v
                                \longrightarrow0
\]
in norm for $v=(d_u-s)f$. It follows on the whole
space by the core property and the uniform resolvent
bound. Products, linear combinations and uniform
approximation now give the same intertwining for
every continuous function vanishing at infinity
of the scaled charges. For instance the two resolvents
generate a self-adjoint algebra separating points
and vanishing nowhere on the line. Applying this
to $s\mapsto\varphi(s^2)$ yields the comparison for
$\varphi(L^2 H)$ and $\varphi(h_c)$ with
$\varphi\in C_0([0,\infty))$.

In particular, write $P_L=\mathbf1_{[a,b]}(L^2H)$ for $0<a<b$. With $P^c=\mathbf1_{[a,b]}(h_c)$,
\begin{equation}
               \|(P_L J_L-J_L P^c)f\|\longrightarrow0
                            \qquad(f\in\mathcal H_c).   \label{eq:gprojectors}
\end{equation}
Approximate the characteristic function by continuous
ones with differences supported on arbitrarily short
intervals around the endpoints. The squared errors
on $J_L f$ are bounded by integrals of continuous
majorants of those intervals, first passing to the
limit for each fixed majorant. The limiting free
measure has no atoms at the endpoints by Fourier
transformation and the null measure of spheres.
This proves \eqref{eq:gprojectors}, regardless of
any discrete physical spectrum. This is strong
transfer on the chosen channel. It does not identify
the orthogonal complement of that channel.

\section{The threshold problem for general compact algebras}
\label{sec:ksstart}
\claim{KS1}{Problem, scope and proof strategy}
Let $\mathfrak g$ be a finite-dimensional compact
semisimple Lie algebra with any invariant positive
metric. Let $G_0$ be the inner group, $G$ the full
metric automorphism group, and $\Pi=G/G_0$.
In the Clifford module of G1
take the canonical lift of the orthogonal color
group as exterior action on eight complex copies.
Take the polarization of the free massive theory
described below, with the empty vector even. Use
the full space of \emph{inner} equivariant fields
for now, leaving $\Pi$ acting by symmetry. There
is no gauge character. Write
\[
        \mathcal K(\mathfrak g)=\ker H,\qquad
        \mathcal E(\mathfrak g)=
         \operatorname{Hom}_{\rm Lie}(\mathfrak{su}(2),
                                       \mathfrak g)/G_0.
\]
Here $H$ is the flat Hamiltonian, including its
self-adjoint realization on this space. The maps
in $\mathcal E$ include the zero map. Let
$\mathcal E_*(\mathfrak g)$ be those classes with
zero Lie algebra centralizer in $\mathfrak g$.
Use the one-dimensional trivial even space for the
zero algebra and the unique zero map there as
distinguished.

In this notation the proposed \emph{equivariant} Kac--Smilga count takes the form
\begin{equation}
   \mathcal K(\mathfrak g)\ \simeq\
                \mathbb C[\mathcal E_*(\mathfrak g)]
     \quad\text{as even }\Pi\text{-modules, with
                      trivial spatial spin action}.    \label{eq:kstarget}
\end{equation}
Brackets on a finite set in this formula denote
the permutation module. The target is an isomorphism
class. Even a proof would not label individual flat
wavefunctions by an intrinsic orthonormal basis.
For the all-inner flat theory it implies the count
proposed in V. Kac and A. Smilga,
\href{https://arxiv.org/abs/hep-th/9908096}{hep-th/9908096},
Theorems 5 and 6 and the preceding deformation argument.
The count and its Lie-theoretic interpretation are prior
predictions. A classical mass deformation by itself
does not control threshold states in its removal.

\paragraph{Relation to the unitary case.}
A central source of the strategy here is the September
2026 preprint
\href{https://github.com/openai/math/blob/main/preprints/The-unique-threshold-bound-state-of-the-SU-N-BFSS-model-September-24-2026/paper.pdf}{OpenAI,
\emph{The unique threshold bound state of the $SU(N)$
BFSS model}}, abbreviated T. In particular
T Sections 4--7 already use transverse charge lines,
corrected lifts, estimates excluding mass on intermediate
scales, profile exhaustion, massive tightness and a
rotation-restricted index to count the unitary case.
We give the proofs
needed here without assuming the preprint's answer
for the kernel of \emph{any} algebra. The main extra
issues are the general stratification, the action of
normalizers on the lines and internal spaces, and
the character comparison. We also use a different
weighted exterior estimate, and a direct test of
confinement by a charge anticommutator. The normalization and operator domains are as in M1 and G1.

\paragraph{Conventions.}
For real unit spin label $u$ put
\begin{align}
 D_u(h,m)={}&-i\sum_i\theta_{\gamma_i u}\cdot\partial_i
       -h\sum_{i<j}\theta_{\gamma_i\gamma_j u}([x_i,x_j])
           +m\mathcal B_u(x),\nonumber\\
 \mathcal B_u(x)={}&\sum_i s_i\theta_{\gamma_i T_0u}(x_i),
 \qquad T_0=\gamma_1\gamma_2\gamma_3,
 \quad s=(2,2,2,-1,-1,-1,-1,-1,-1).                  \label{eq:kscharge}
\end{align}
Write $\theta_b(v)$ for the contraction in both
spin and color as in G1. Use real symmetric gamma
matrices with ordered volume $+1$. Reversing a spatial
coordinate fixes the flat convention when necessary.
For the exterior lift use the vacuum minimizing
$i\theta^t T_0\theta/2$ on a single color.
A change between complex polarizations on the spin
labels can twist a disconnected color action by a
determinant. The choice here is part of the statement.
At $m=0$ the label square is independent of $u$
on inner equivariants by G1. In particular
$D_u=D_u(1,0)$, $D_u^2=H$ and
$\ker D_u=\mathcal K(\mathfrak g)$ for every such
$u$. Essential self-adjointness on invariant compact
tests holds for each real charge by the cutoff proof
of G1, with the linear mass term also allowed.
The closure of the average of the sixteen squared
charge norms is the form of the massive Hamiltonian
$H(h,m)$. We specify separately when the averaged
form or a single charge is used.

We use the physical coordinate $x$ and the large
length $L$ as in G2. The charge under observation is
\begin{equation}
       \mathcal A_L(m)=L D_u + m\mathcal B_u(x/L).
                                                        \label{eq:ksdilation}
\end{equation}
Equivalently in the coordinates $x/L$ it is exactly
$D_u(L^3,m)$. This is the fixed-mass, strong-coupling
limit in T. In physical units it is the small-mass
test $L D_u(1,m/L^2)$. No limit in the rank or metric
couplings is taken. First we analyze the geometry
and the flat annular estimates, without using any
massive index. We then specialize the same lifts to
the real-charge comparison at $m=1$.

\claim{KS2}{Levi types and the space of their centers}
The compact root structure used here includes conjugacy
of maximal tori, connectedness of the centralizer of a
torus in a connected compact group, and the description
of a Lie centralizer by roots vanishing on the torus.
For example the connectedness assertion follows by
moving a maximal torus inside the identity component
of the centralizer back to a chosen one, and using that
the Weyl elements fixing a generic torus vector form
the reflection group generated by the vanishing roots.
Representatives of those reflections lie in the
connected root subgroups of the centralizer.

Consider a nonzero commuting tuple. Its centralizer
$\mathfrak l$ is the centralizer of a torus and has
the orthogonal splitting
\[
  \mathfrak l=\mathfrak z\oplus\mathfrak s,\qquad
  \mathfrak s=[\mathfrak l,\mathfrak l],\quad
  \mathfrak m=\mathfrak l^\perp .
\]
Here $\mathfrak z$ is the center and has dimension
$c\ge1$. The tuple belongs to $\mathfrak z^9$ and
$\mathfrak l=Z_{\mathfrak g}(\mathfrak z)$. We call
these centralizers Levis, including Cartan subalgebras
and allowing $\mathfrak g$ itself at zero. Up to
inner conjugacy there are finitely many possibilities,
by the subsets of roots vanishing on the tuple in
a chosen Cartan. The semisimple algebra $\mathfrak s$
for a proper Levi has strictly smaller rank. A compact
coordinate description of the nonzero strata is
\begin{equation}
   B_{\mathfrak l}=\{q\in\mathfrak z^9:
                         Z_{\mathfrak g}(q)=\mathfrak l\},
   \qquad
   N=N_{G_0}(\mathfrak z),\quad C=Z_{G_0}(\mathfrak z),
   \qquad W_{\mathfrak l}=N/C .                        \label{eq:kslevi}
\end{equation}
We use $C$ for this group only in the threshold
discussion. It is connected, with Lie algebra
$\mathfrak l$. The normalizer has the same Lie algebra.
A bracket with a central element, if central in
$\mathfrak l$, is orthogonal to $\mathfrak z$ and
hence zero. Thus $W_{\mathfrak l}$ is finite.
It acts freely on $B_{\mathfrak l}$, since the
pointwise stabilizer of $q$ is a connected centralizer
with exactly that Lie algebra, hence $C$. The complement
is a finite union of linear spaces of codimension
nine, given by nonzero restricted roots vanishing on
the nine entries. In particular $B_{\mathfrak l}$
is connected and simply connected by general position.
No ordering of roots inside a chamber has been chosen.
The commuting quotient is a disjoint union of
$B_{\mathfrak l}/W_{\mathfrak l}$ and the origin.
Two representatives of the same type can be
conjugate only by the indicated normalizer when
their center subspace is fixed.

For $q\in B_{\mathfrak l}$ put
\[
     \mathcal N_q=\{z\in\mathfrak m^9:\sum_i[q_i,z_i]=0\}.
\]
The stratum upstairs is the embedded homogeneous
family $G_0\times_N B_{\mathfrak l}$. Its normal
space is $\mathfrak s^9\oplus\mathcal N_q$.
In fact the tangent space consists of $\mathfrak z^9$
and $[w,q]$ for $w\in\mathfrak m$, orthogonal
independent spaces, and the local inverse is
continuous by compactness as in G2. Therefore there
is a tube with parametrization unique modulo $N$, given by
\begin{equation}
     x=g(Lq+y+L^{-1/2}z),\qquad
     y\in\mathfrak s^9,\ z\in\mathcal N_q,\quad
          Y=y/L,\quad \eta=L^{-3/2}.
                                                       \label{eq:ksnormal}
\end{equation}
The tube is chosen for $|Y|+\eta|z|$ sufficiently
small on compact center patches. A positive smooth
invariant radius depending on $q$ works on the whole
regular base, by shrinking as necessary, including
near its missing planes. When using a spatially
invariant tube take an invariant smaller radius,
possible by compactness of the rotation group.
The action on fields uses the color lift for $N$.
Within a small patch modulo $W_{\mathfrak l}$ it
requires $C$ equivariance on $y,z$ with spin.
The center spin, internal spin and transverse spin
are split by the graded tensor convention in that
order. Exterior lifts respect this convention.

\section{A uniform test for escape in the massive system}
\claim{KS3}{A central component of the charge}
We give the large-radius bound before the finer analysis
near a stratum. It is independent of the spectral profile
estimates and of any count of vacua. Write $Q_{h,M}$
for the form averaging the sixteen squared charge norms
in \eqref{eq:kscharge}.
There are $a_0>0$, $M_0<\infty$ and $C_0<\infty$
depending on the fixed metric algebra such that
\begin{equation}
   Q_{h,M}(\psi)\ge a_0 M^2\|\psi\|^2,\quad
     1\le |x|\le4\ \text{on the support},\quad
              M\ge M_0,\quad h/M\ge C_0 .              \label{eq:ksconf}
\end{equation}
We use inner-equivariant fields without a rotation
restriction. The constants 1 and 4 can be replaced
by any fixed strictly positive inner and finite
outer radii.

Here is a proof by contradiction. Failure gives
$M\to\infty$, $h/M\to\infty$ and unit shell vectors
with $Q_{h,M}=o(M^2)$. Initial computations may be
made on compact smooth tests in a slightly larger
fixed annulus by graph approximation and cutoffs.
Subtract the mass term at a cost $O(M)$ in each
charge norm. The exact flat square from G1, with
spin potential bounded by $C h$ here, gives
\begin{equation}
       h^2\int \sum_{i<j}|[x_i,x_j]|^2|\psi|^2
                                       \le C(M^2+h).   \label{eq:ksrawmass}
\end{equation}
The norm measures thus concentrate on commuting
tuples. Take a point of their limiting support
there, after subselection. Its centralizer is
proper. Use the normal coordinates of KS2 at scale
one, now calling the displacement in $\mathcal N_q$
simply $z$. On a sufficiently small patch
\begin{equation}
                  |z|\le C\left(\sum_{i<j}
                              |[x_i,x_j]|^2\right)^{1/2}.
                                                       \label{eq:ksz}
\end{equation}
Indeed in the $\mathfrak m$ component the leading
linear map on $z$ is
$([q_i,z_j]+[z_i,q_j])_{i<j}$, whose squared norm
is $\sum_{\alpha\ {\rm outside}}\omega_\alpha^2
|z^\alpha|^2$ as in G2. The other terms are bounded
by $C(|y|+|z|)|z|$, since brackets of two centralizer
entries are in $\mathfrak l$. Shrink the patch to
absorb them. This holds also at a singular commuting
tuple of any type by taking its own centralizer.

Multiply by a smooth invariant cutoff in the patch
equal to one near that orbit. The localized vectors
$\varphi$ have norm bounded below and all their
massive charge norms are still $o(M)$ by the
bounded cutoff commutator. Choose $j$ for which
the central reference coordinate $q_j^0$ is nonzero.
Define $w(x)=g q_j^0$ in the tube. This is well
defined and smooth on a saturated small patch since
$C$ fixes $q_j^0$ and the other finite images can
be separated. Use a larger cutoff for the definition
outside the support. On the localized support
\[
         (x_j,w)\ge c>0,\qquad
        |([x_i,x_k],w)|\le C|z|^2.
\]
For the latter assertion the two terms involving
one or two centralizer entries vanish when paired
with $q_j^0$ by invariance and centrality.

For each spin basis vector $v$ take the bounded odd
test $S_v=\theta_{\gamma_j T_0 v}(w(x))$.
Average $\{D_v(h,M),S_v\}$ over the basis.
The first derivatives on the input vanish exactly
since $\operatorname{tr}\gamma_i\gamma_j T_0=0$
for all $i,j$. To see the trace statement, the
product reduces up to sign to a nonempty gamma
monomial of degree strictly below nine, with zero
trace by conjugating with a suitable gamma matrix.
The derivatives of $w$ give a matrix term bounded
independently of $h,M$. The mass term is exactly
$M s_j(x_j,w)$ since
$\operatorname{tr}(\gamma_i T_0)^t\gamma_j T_0
=16\delta_{ij}$. The remaining interaction term
is bounded by $C h |z|^2$.
In the expectation on $\varphi$ its size is at most
$C(M^2/h+1)=o(M)$ by \eqref{eq:ksrawmass} and
\eqref{eq:ksz}. The mass contribution has absolute
value at least $c M\|\varphi\|^2$. On the other
hand each anticommutator has expectation of size
$o(M)$ by Cauchy--Schwarz and the bounded test.
This contradiction proves \eqref{eq:ksconf}.
In particular there is no need to split at
$M\sim\sqrt h$ or to compare sixteen different
fast projections for this estimate.

\paragraph{Return to the spatial scale.}
With base parameters $h,m>0$ dilation of the shell
$R\le|x|\le4R$ gives parameters $hR^3,mR^2$ on
the unit shell and multiplies the form by $R^2$.
Hence $Q_{h,m}\ge a_0 m^2 R^2$ in the shell when
$mR^2\ge M_0$ and $hR/m\ge C_0$. On a squared
partition of unity into an inner ball and dyadic
exterior shells the sum of squared cutoff gradients
is bounded by $C/R^2$ for initial radius $R$.
Such a partition follows by normalizing a fixed
overlapping system of dilated smooth bumps.
By the Clifford product rule the sum of localized
forms equals the original form plus one half the
integrated sum of the squared gradients. This
holds first with finitely many intersecting supports,
then for graph vectors by approximation and Fatou.
Discarding the inner nonnegative form gives
\begin{equation}
      \int_{|x|>4R}|\psi|^2
       \le \frac{C}{m^2R^2}
              \left(Q_{h,m}(\psi)+R^{-2}\|\psi\|^2\right).
                                                        \label{eq:kstight}
\end{equation}
This gives uniform tightness in the coordinates $x/L$
of \eqref{eq:ksdilation} for bounded averaged form
there and fixed $m>0$. At any fixed positive $h,m$
it also gives ordinary compactness of the form
embedding by interior ellipticity and Rellich
compactness, in finite multiplicity. A separate
inequality is needed to use this with a single
massive charge on a rotation-restricted subspace.

\section{A common tube at a proper Levi}
\label{sec:kstube}
\claim{KS4}{A charge in orthogonal normal coordinates}
We give the estimates needed at \emph{fixed} rescaled
mass $m$ in \eqref{eq:ksdilation}. They parallel T
Section 4, now using the actual normal bundle of
each stratum in place of first-axis slices. This
choice avoids a change of gauge across separating
axes and is covariant under spatial rotations.
Use \eqref{eq:ksnormal}. All uniform estimates in
this section are on compact center interiors, for
$|Y|+\eta|z|$ sufficiently small there. Write
$b=q+Y\in\mathfrak l^9$ in the scaled coordinates.
We use Lebesgue measure in $q,y$ and in the normal
fibers, separating the positive density, as in G2.
The derivative denoted by $\partial_b$ acts as
$\partial_q$ and $L\partial_y$ in these conventions.
A constant Jacobian for this change is absorbed in
the unitary coordinate map.

In a local orthonormal frame $N_q$ of the normal
space $\mathcal N_q$ write $z=N_q\zeta$. In formulas
with matrices write $N_q^t$ for its transpose,
distinguishing this frame from the normalizer $N$.
Let $\mathcal O_q$ be the orbit tangent
$J_q\mathfrak m$, where $J_b w=[w,b]$ entrywise.
Put $\mathcal T_q=\mathfrak l^9\oplus\mathcal O_q$.
Write $P$ with a space subscript for Euclidean projection.
The differential of the scaled coordinates, in a
moving color frame, is
\begin{align*}
 Z &= v+J_b w+\eta B_z(v,w)+\eta N_q\dot\zeta ,\\
 B_z(v,w)&=(\partial_{v_{\mathfrak z}}N_q)\zeta+[w,z],
\end{align*}
where $v$ varies $b$ and $w\in\mathfrak m$ varies
the orbit representative. In particular the angular
spin derivative is again $\rho(\operatorname{ad}w)$.
The pair $(v_\eta,w_\eta)$ is determined by projecting
the equation to $\mathcal T_q$. At $\eta=0$ the
coefficient map is block diagonal with inverse giving
\begin{equation}
       v_0=P_{\mathfrak l^9} Z,\qquad
       w_0=(P_{\mathcal O_q}J_b)^{-1}P_{\mathcal O_q}Z .
                                                       \label{eq:ksorbit}
\end{equation}
Here $[\mathfrak m,\mathfrak l]\subset\mathfrak m$
and the indicated map is invertible for small $Y$.
The true solution differs by $O(\eta|\zeta||Z|)$,
and the remaining coefficient is
\begin{equation}
 \dot\zeta=\eta^{-1}N_q^t(Z-J_b w_0)
    -N_q^t\big(B_z(v_\eta,w_\eta)
                     +\eta^{-1}J_b(w_\eta-w_0)\big).
                                                       \label{eq:ksfastder}
\end{equation}
The first term is zero for $Z\in\mathfrak l^9$.
All coefficient estimates follow by smooth inversion
on the compact patch in $(b,\eta\zeta)$. For example
$(w_\eta-w_0)/\eta$ is linear in $\zeta$ with
coefficients smooth in those variables, by integrating
the derivative along the segment from zero normal
displacement.

Up to an overall positive constant independent of
$b,\zeta$, the density is the absolute determinant
of the projected tangent map just used. Thus it is
\begin{equation}
     j(b)\,h_\eta(b,\zeta),\qquad
      j(b)=|\det(P_{\mathcal O_q}J_b)|,\quad
      h_\eta=1+O(\eta|\zeta|).                          \label{eq:ksden}
\end{equation}
At $Y=0$, $j(q)=\prod_{\alpha>0,\ {\rm outside}}
\omega_\alpha^2$, using the roots outside $\mathfrak l$.
Indeed a Cartan of $\mathfrak l$ is a Cartan of the full
algebra, and $J_q$ on each outside root plane scales
both lengths by $\omega_\alpha$. The angular measure
is the invariant one on $G_0/C$, since the $\mathfrak m$
frame is orthonormal there before applying the orbit
map. Terms from changing a local angular section by
an element of $C$ are precisely accounted for by
equivariance. One can check the differential at each
representative by taking $g\exp(tw)$ with
$w\in\mathfrak m$ there. There is no choice of
connection imposed on a quotient wavefunction.

After multiplication by the positive square root
of \eqref{eq:ksden} and the constant factors, the
scaled operator is
\begin{align}
 \mathcal A_L(m)&=\eta^{-1} Q_b + D_{\rm slow}
                                  + R_\eta,\nonumber\\
 D_{\rm slow}&=d_{\mathfrak z,u}(m)+L D_{\mathfrak s,u}
                                      +m\mathcal B_u(Y),
                                                       \label{eq:ksexp}\\
 d_{\mathfrak z,u}(m)&=-i\sum_{i,h\in\mathfrak z}
             \theta_h(\gamma_i u)\partial_{q_{ih}}
                                          +m\mathcal B_u(q).\nonumber
\end{align}
The sum over $h$ here and below means an orthonormal
color basis and $i$ ranges over all nine entries.
$D_{\mathfrak s,u}$ is the ordinary \emph{flat}
charge in $y$ with bracket of $\mathfrak s$.
In fact the pure bracket of $b$ in scaled coordinates
is $L^3[Y_i,Y_j]=L[y_i,y_j]$. All operators use the
graded embeddings. The fast charge $Q_b$ is made
only from perpendicular Clifford letters. Its kinetic
part uses the first coefficient in \eqref{eq:ksfastder}
without $\eta^{-1}$, contracted against $-i\Theta(Z)$
over orthonormal tuple directions $Z$ as in G2.
Its multiplication is
\[
        -\sum_{i<j}\theta_{\gamma_i\gamma_j u}
                  \big([b_i,z_j]+[z_i,b_j]\big).
\]
As a fiber differential operator it is symmetric, linear
in $(\partial_\zeta,\zeta)$ with smooth coefficients in
$b$. It anticommutes with each slow Clifford letter.
When regarding it on the fast space alone one removes
the preceding slow grading. The kernel and gap of its
square are unaffected by this convention.

The remaining coefficients in $R_\eta$ are sums
of terms with bounds of the form
\begin{equation}
   C(1+|\zeta|^2),\qquad
   C|\zeta|\,\partial_\zeta,\qquad
   C\eta|\zeta|\,\partial_b .                         \label{eq:ksrem}
\end{equation}
These are bounds on coefficients with derivatives to
the right. The first includes the bounded angular
spin terms, the derivative of the log density, the
quadratic normal interaction and the fast mass term.
The second comes from the second term of
\eqref{eq:ksfastder}, and the last from $v_\eta-v_0$.
For the density, the $\zeta$ derivative of $\log h_\eta$
is $O(\eta)$ and the $b$ derivatives of the log density
are bounded. The $\partial_\zeta$ coefficients have
bounded first $\zeta$ derivatives. All estimates are
uniform on the shrunken tube, with smooth dependence
on $(b,\eta\zeta)$ after the displayed powers of
$\zeta$ have been taken out. This derivation in
particular retains the term with a slow derivative
instead of treating the remainder as a bounded operator.

At $Y=0$ the leading coefficients of $R_\eta$ at
$\eta=0$ are exactly the multiplicative and
normal-derivative terms of \eqref{eq:graw}, with
$\mathfrak t$ replaced as tangent colors by
$\mathfrak l$ and the orbit restricted to
$\mathfrak m$. Indeed $N_q^t J_q=0$, so the last
part in \eqref{eq:ksfastder} involving $J_q$ disappears.
Use the frame independent of $Y$. The internal
logarithmic derivative of $j$ at $Y=0$ is zero
since $j$ is invariant under the connected centralizer,
and $\mathfrak s^9$ has no invariant linear form there.
The orbital spin cancellation in G3 now gives a vector
in $\mathfrak l$ fixed by that centralizer, hence in
$\mathfrak z$. Its components in $\mathfrak z$ are
exactly the outside-root sum in G3. In particular,
on the transverse vacuum described next, the
compression of these limiting remainder terms is zero.

\section{The transverse line and the normalizer}
\claim{KS5}{A coherent untwisted vacuum}
In \eqref{eq:ksexp} first take $Y=0$. On the space
invariant under the connected \emph{central torus}
of $C$, acting on the fast variables alone, the
square of $Q_q$ is \eqref{eq:gosc} with just the
outside roots. In the direct Clifford square the
additional angular terms have generator
$\operatorname{ad}(\sum_i (u,\gamma_i u)q_i)$ and
vanish on this subspace. One way to verify this
point about the group is to use the ambient square
before restriction. The Gauss term in $iD_u^2$ is
$\sum_i (u,\gamma_i u)
 (\partial_{[x_i,x]}-\rho(\operatorname{ad}x_i))$
by G1. At $x=q$ each $q_i$ is central in $\mathfrak l$.
In normal coordinates its linear action preserves the
normal space and annihilates all the slow colors.
Using the exact square on arbitrary values of
compact equivariant tests would require some care.
At $Y=0$ there can be an
additional connected stabilizer, so this argument
must not assume all such values are available there.

Here is a direct fiber calculation bypassing that
issue. Rotate the spatial frame separately in each
outside root plane calculation, sending its displacement
to $\omega e_1$, and rotate $u$ and the Clifford labels
accordingly. This is a numerical basis change.
The charges for distinct roots anticommute. For one
root suppress the two color indices and denote its
complex structure by $J$. Put $a_j=\gamma_j u$,
$b_j=\gamma_1\gamma_j u$ for $2\le j\le9$.
Then
\[
 Q=\sum_{j=2}^9\big(-i\theta_{a_j}\cdot\partial_j
                             -\omega\theta_{b_j}(J z_j)\big).
\]
Each list is orthonormal and
$(a_j,b_k)=-(u,\gamma_1u)\delta_{jk}$ by the
vanishing of real skew quadratic forms.
Put $\lambda=(u,\gamma_1 u)$. For the differentiated
potential the symmetric spin projection of
$\sum_{j=2}^9 a_j b_j^t$ is
$(\gamma_1-\lambda I)/2$ by \eqref{eq:jspin}
with the reversed bivector order. Thus a direct
square gives
\[
 Q^2=-\Delta/2+\omega^2|z|^2/2+
       \omega b^\dagger\gamma_1 b
       -i\omega\lambda\big(\partial_{Jz}-\rho(J)\big).
\]
Here $b$ without a subscript denotes the column
of annihilators in G2. For example the derivative
term uses $(a_j,b_k)$ and the term from $-\lambda I$
is $+i\omega\lambda\rho(J)$ since the differentiated
coefficient is $J_{BA}$ multiplying
$\theta_{aA}\theta_{bB}$. On summing the roots,
$\omega\lambda$ is the value of the root on
$\sum_i(u,\gamma_i u)q_i$, proving the assertion.
Neutrality under the central torus is enough. Individual
root neutrality is not required of general tests.

It follows that the normalized fast vacuum has the
oscillator and occupation description in G2. It is
even and is fixed under $C$. We prove this including
the exact phases for all group transformations used
later. Use G2's flat real determinant frames for the
outside roots on $B_{\mathfrak l}$, with their normalized
positive Gaussian. The invariant central-torus space
gives a unique vacuum line, hence every metric color
automorphism carrying one Levi to another sends the
line to the corresponding line. The same holds under
the natural spin rotations on all nine spatial labels.
The chosen flat connection is intrinsic. The spin
part uses ordinary differentiation in a fixed
perpendicular color Clifford space and projection
onto the line, and the normalized positive real
Gaussian has zero diagonal derivative. Constant
unitary color identifications and spin rotations
preserve it. Thus the phase comparison of two parallel
frames under any fixed such map is independent of
the center tuple. It remains to normalize these phases
simultaneously, including orientation-reversing color
maps. The following is the last-six-directions
argument of T Lemma 4.3 applied without restricting
the maps to unitary block permutations.

Take the first three spatial entries of $q$ to be
zero and keep all outside root displacements nonzero.
Such points exist and form a connected set because
the removed subspaces now have codimension six.
Let $\Omega_0$ be the empty $T_0$-polarized spin
vector for the perpendicular colors. It is fixed
by every color map in the chosen exterior convention,
including maps between identified perpendicular
spaces. The spin vacuum for one outside root pair
has nonzero overlap with the corresponding two-color
part of $\Omega_0$. To see this, the two real orthogonal
complex structures specifying the pure vacua on the
Majorana space are, up to signs, $T_0\otimes I$
and $\gamma(v_\alpha/\omega_\alpha)\otimes J_\alpha$.
The second follows by diagonalizing the occupation
Hamiltonian in G2, or by taking its normalized
skew matrix. They anticommute, since $T_0$ anticommutes
with the last six gamma matrices. The annihilator
space for one vacuum therefore projects isomorphically
onto the annihilator space for the other. Indeed an
eigenvector of one complex structure cannot be an
eigenvector of the other, and both half dimensions
are equal. The new annihilation equations are
contractions plus creators in a graph over the old
annihilators. If the lowest nonzero exterior component
in their common solution had positive degree, its
contractions would all vanish by taking the equations
one degree lower, which is impossible. This also
proves even parity, since the ground line has definite
parity.

The phase of the overlap with a parallel frame is
constant on these last-six configurations. For each
root plane the displacement direction varies on a
five-sphere. The connected $\operatorname{Spin}(6)$
acting on its spin labels transports the real
occupied determinant frame without a sign along a
continuous path, and fixes the empty vector. In fact
its infinitesimal action is by real traceless skew
matrices in the occupation basis and it preserves
$T_0$ with zero complex trace by semisimplicity.
The Gaussian contributes no phase. The product of
the pair comparisons gives the assertion, even when
the displacements of different roots are related.
One may first treat the factors independently.
As a result the choice of positive overlap determines
a single parallel vacuum $\chi_q$ over each whole
$B_{\mathfrak l}$. Every color identification mentioned
above respects these choices on the last-six set and
therefore everywhere. This includes $C$, the full
normalizer, and maps between conjugacy types induced
by outer automorphisms. The relative phase for a
spatial rotation is constant in $q$. As a function
of the rotation it is a continuous one-dimensional
character of $\operatorname{Spin}(9)$, hence trivial.
This proves the claimed covariance. Reordering
orthogonal color factors uses the canonical graded
tensor identifications. The fast vector is even.

\claim{KS6}{A line for a nearby noncommuting internal tuple}
Work locally in $q$ and on the central-torus invariant
fast space. This invariant space is fixed in a
trivialization respecting the weight planes. Such
trivializations exist locally by choosing orthonormal
bases in the hyperplanes $v_\alpha^\perp$ and using
the same real basis on both color coordinates of a
root. The operator $Q_b$ preserves this subspace since
the central torus fixes $\mathfrak l$ pointwise.
Closedness and domain assertions can be proved using
the Hermite basis at a fixed reference $q^0$. On
the invariant space $Q_{q^0}$ is symmetric with
square the oscillator and finite spin shifts of KS5.
The sum of its finite-energy eigenspaces is invariant,
since the square and charge commute on polynomial
Gaussians and the energy spaces there are finite.
On each, the square identity gives a Hermitian
matrix. This proves essential self-adjointness on
their span. Its graph norm is equivalent to the
oscillator first-order norm controlling both
$\zeta$ and $\partial_\zeta$.

The difference $Q_b-Q_{q^0}$ has relative graph bound
$O(|q-q^0|+|Y|)$ by its explicit linear coefficients.
The small relative bound gives self-adjointness on
the same domain and the resolvent Neumann series
on a small circle about zero, enclosing just the
initial simple eigenvalue. After shrinking the patch
the projection $P_b$ remains rank one on the fast
space. Oddness and isolation by the symmetric circle
force its eigenvalue to remain zero. The complementary
gap is uniform on the compact interiors used here.
These statements refer to one chosen unit $u$.
There is no need for identical nearby projections
for different charges.

The projection is smooth, with bounded oscillator
seminorms of its unit section and derivatives through
any prescribed finite orders after shrinking.
Here are details for the graph-level assertion.
Use the scale of powers of $1+\mathcal H_f(q^0)$
in half steps. The unperturbed resolvent on the
circle gains one step, since the charge preserves
each square eigenspace and has eigenvalues of modulus
the square root of its energy. The difference loses
one step with the same small factor, by the single
raising and lowering formulas in each fixed root
coordinate. The estimates hold on the ambient Hermite
spaces for the differences and then on the invariant
part. Thus on each finite list of levels the same
resolvent expansion and its derivatives converge
on a sufficiently small neighborhood. Apply the
Riesz integral to a smooth reference Gaussian
section there. Finite compact covers give the needed
bounds. We may choose
\begin{equation}
     \chi_b=\frac{P_b\chi_q}{\|P_b\chi_q\|},\qquad
       \langle\chi_q,\partial_b\chi_b|_{Y=0}\rangle=0 .
                                                        \label{eq:ksnear}
\end{equation}
The zero derivative pairing in $Y$ follows from
$P\,dP\,P=0$, and the one in $q$ follows from
parallelism in KS5. Orthogonal changes of normal
frame preserve the zero pairing at $Y=0$.
The section is even and equivariant under $C$ and
all normalizer and metric color identifications,
by its construction. For rotations it transforms
together with the charge label. The spaces at
$Y=0$ are independent of that label.

\section{Uniform projection and a test of the center charge}
\claim{KS7}{Local graph bounds}
Fix a center patch as in KS4--6. Suppose $\psi_L$
has bounded norm and bounded local $\mathcal A_L(m)$
graph norm, for fixed $m\ge0$. A local assertion means
after multiplying by any fixed smooth invariant cutoff
of the scaled coordinates supported in a compact
interior of the region in question. The commutator
cost for such cutoffs is bounded independently of $L$.
In the following estimates we have made one such
localization inside a tube with compact center
projection. Use the same symbol for the field in
product measure, extended by zero. For $P_b$ as
in KS6, put $P_b\psi_L=\chi_b f_L$. Then
\begin{align}
    \|(1-P_b)\psi_L\|&\longrightarrow0,\nonumber\\
    \|\nabla_q f_L\| + L\|D_{\mathfrak s,u} f_L\|
                     &\le C .                          \label{eq:kslocal}
\end{align}
The coefficient $f_L$ has inner $\mathfrak s$
equivariance. This estimate does not impose
$\mathfrak s$ kernel uniqueness or a bound on the
moments of that kernel.

First subtract the mass multiplier, bounded on
the prescribed support. Write $X=x/L$. By the
exact flat square with coupling $L^3=\eta^{-2}$,
\[
  \|\nabla_X\psi_L\|+\eta^{-2}
          \left\|\Big(\sum_{i<j}|[X_i,X_j]|^2\Big)^{1/2}
                                          \psi_L\right\|
                           \le C\eta^{-1}
\]
in the full scaled coordinates, since the spin
potential is $O(\eta^{-2})$ on the compact support.
This follows on localized graph vectors by the
compact core approximation of G1. In product measure,
\eqref{eq:ksz}, the forward tube differential and
the density bounds give
\begin{equation}
    \||\zeta|\psi_L\|+\|\partial_\zeta\psi_L\|
                         +\eta\|\partial_b\psi_L\|\le C .
                                                       \label{eq:kskin}
\end{equation}
The normal derivative has the extra factor $\eta$
in the forward map. Base columns and log derivatives
stay bounded. One can use local angular representatives
and integrate these bounds over the compact angular
variables. No estimate of an unprojected second
derivative has been used.

Let $\rho_M$ cut off at $|\zeta|\le 2M$, with value
one at $|\zeta|\le M$ and derivative bounded by $C/M$.
The discarded norm is $O(1/M)$. In \eqref{eq:ksexp}
the terms in $\eta R_\eta\rho_M\psi_L$ tend to zero
for each fixed $M$ by \eqref{eq:kskin}. The commutator
of $\eta\mathcal A_L$ with $\rho_M$ has size at most
$C/M+o_M(1)$ as $L\to\infty$, directly from the
coefficients. Thus
\[
 \limsup_{L\to\infty}
        \|(Q_b+\eta D_{\rm slow})\rho_M\psi_L\|\le C/M .
\]
When squaring, all slow multiplication terms
anticommute with $Q_b$ and the only mixed terms
come from $\partial_b Q_b$ in the kinetic part,
with a factor $\eta$. Their expectations tend to
zero since the differentiated coefficients still
multiply only $\partial_\zeta,\zeta$. More explicitly
the differentiated operator is
$-i\sum_{i,A\in\mathfrak l}
\theta_A(\gamma_i u)(\partial_{b_{iA}} Q_b)$.
The formula follows first on compact smooth fields
in the chart and then by local first-order graph
approximation for fixed $L,M$, with the centralizer
symmetry obtained by averaging. The fast square
has a uniform gap on the central-torus invariant
complement, and $\rho_M\psi_L$ is in this invariant
space because the torus acts trivially on the
slow entries and their spin. Drop the other
nonnegative square and let $M\to\infty$. This
proves the first assertion of \eqref{eq:kslocal}.

Project \eqref{eq:ksexp} on $\chi_b$. In the
projection of $R_\eta$, put the indicated polynomial
weights onto the bra, integrating the fast derivative
by parts. The derivative of its coefficient is
bounded by KS4. The slow-derivative term is bounded
by $C\eta\|\partial_b\psi_L\|$ using the uniform
moment of the bra. The projection of $Q_b$ vanishes.
The fast section is even and its base derivative
has bounded norm, so passing the slow derivative
through the fiber pairing costs $O(1)$ in norm.
We obtain
\[
        \|(d_{\mathfrak z,u}(0)+L D_{\mathfrak s,u})
                                                  f_L\|\le C
\]
after removing the bounded mass on the patch. By
the equivariance of $\chi_b$, $f_L$ is invariant
under the connected inner group on the internal
algebra. The graded summands anticommute on separate
factors. The squared norm is
$\|\nabla_q f_L\|^2/2+L^2\|D_{\mathfrak s,u} f_L\|^2$.
This equality extends to the present fields by
local $H^1$ approximation and compact-group averaging,
using that $y$ is bounded for fixed $L$ on the
support. This proves the second assertion. The
argument estimating the remainder only \emph{after}
projection is important since the raw bound for a
slow derivative alone grows like $\eta^{-1}$.

\claim{KS8}{Lifting a center test multiplied by an internal kernel}
Let $\mathcal K(\mathfrak s)$ be the actual flat
inner kernel of the internal algebra. In the argument
by induction below it is already finite dimensional,
and its vectors $\omega$ have
\begin{equation}
             \nabla_y\omega\in L^2,\qquad
          \omega\text{ smooth on compact sets}.         \label{eq:ksomega}
\end{equation}
These statements will be obtained from a dyadic
estimate before proceeding to the next rank.
Consider the profile space
\begin{equation}
 \mathcal P_{\mathfrak l}
     = L^2\big(\mathfrak z^9;\mathcal S_c\otimes
                    \mathcal K(\mathfrak s)\big)^{W_{\mathfrak l}}.
                                                        \label{eq:ksprof}
\end{equation}
Here $\mathcal S_c$ denotes the $16c$-generator
center spin module. The finite group acts linearly
on center coordinates and by the prescribed exterior
lift on center spin and the induced metric
automorphism on the internal kernel. The subgroup
$C$ induces only inner transformations on $\mathfrak s$.
KS5 proves that no other character enters.
Use Lebesgue measure on the whole center space, so
that the constant factors in the extension to the
tube account for the finite copies. Color transport
between different Levi representatives is by the
same rule.

Let $f$ be a smooth equivariant center test of compact
support in $B_{\mathfrak l}$ with these coefficients,
written as $f(q,y)$. In the tube use the leading
product $\chi_b f$ multiplied by a smooth invariant
tube cutoff $\lambda(q,Y,\eta z)$ equal to one
near zero displacement. Extend by zero. Denote the
map with this prescription by $J_{\mathfrak l,L}$,
using the product measure convention. It is a
contraction, with $J_{\mathfrak l,L}^*
J_{\mathfrak l,L}\to I$ strongly by dominated
convergence for each fixed test and then by density.
The same holds if the leading factor is $\chi_q$
instead, and these choices differ by a strongly
vanishing operator. We take $\chi_q$ for $J$ when
discussing rotations so that $J$ is covariant and
independent of $u$. Lifts on distinct Levi types
are asymptotically orthogonal on fixed vectors.
Indeed compact base supports have disjoint compact
images in the scaled quotient and the lifts concentrate
in any fixed neighborhood of their respective
images by dominated convergence, first on the tests.
The assertions extend by boundedness.

There exist corrected compact equivariant vectors
$w_L$ such that
\begin{equation}
  \|w_L-J_{\mathfrak l,L} f\|+
  \|\mathcal A_L(m)w_L-
            J_{\mathfrak l,L} d_{\mathfrak z,u}(m) f\|
                                         \longrightarrow0 .
                                                       \label{eq:kslift}
\end{equation}
The charge on the right acts only on the center.
The corrected lifts may be chosen in a tube with
scaled norm bounded above and away from zero for
each compact base support. The estimate is also
valid after taking the prescribed grading projection
and averaging over a compact group fixing the label
and the profile, when these operations commute with
the charge or intertwine it with the corresponding
graded sign.

\paragraph{Proof of the correction.}
Work first on one local patch. Apply \eqref{eq:ksexp}
to $\lambda\chi_b f$. The fast charge kills the
section before the cutoff. The Clifford term $L D_{\mathfrak s,u}$
kills the internal input before differentiation of
the section and cutoff. Differentiation on the section
gives $\partial_b\chi_b$, without a large factor
since $\partial_y\chi_b=L^{-1}\partial_Y\chi_b$.
Differentiation of the cutoff is bounded in the
scaled charge and supported off zero displacement
on the compact base support, hence tends to zero
in norm on this input. For example the normal
derivative has a factor $\eta$ canceling $\eta^{-1}$.
For large $y$ one can use the $L^2$ tail of $\omega$
alone. The corresponding estimates follow also
by taking the cutoff as a smooth function of the
original scaled coordinates on the fixed tube.

The internal mass term $m\mathcal B_u(Y)$ is bounded
on the tube and tends pointwise to zero at fixed $y$.
The slow derivative in \eqref{eq:ksrem} has the
only potentially large action on the internal
function, bounded by $C\eta L\|\nabla_y\omega\|=o(1)$
by \eqref{eq:ksomega}. All remaining terms beyond
$\lambda\chi_b d_{\mathfrak z,u}(m)f$ converge in
product-space norm to the expression at $Y=0$,
$\eta=0$ with cutoff removed. This follows by the
finite oscillator moment bounds for the section
and derivatives, smoothness and dominated convergence,
first for bounded $y,\zeta$ and then with uniform
tails. One needs only a finite list of moment
orders for \eqref{eq:ksrem}. The limiting extra
term $F_f$ consists of the $\partial_b\chi_b$ terms
and the leading remainder on $\chi_q f$. It is a
smooth compact-base coefficient acting on the spin
and on $f(q,y)$ without differentiating its internal
functions. Its fast projection is zero by
\eqref{eq:ksnear} and the cancellation at the end of
KS4. It is a polynomial Gaussian in the normal
variable. Indeed at $Y=0$ the derivative of the
kernel section off the line is
$-Q_q^{-1}(1-P_q)(\partial_b Q_b)\chi_q$ by
differentiating the fast equation. Inversion on
these data preserves finite Hermite expansions as
in G4. The coefficients and their derivatives are
smooth on compact interiors, even at fast frequency
coincidences.

Add the correction $-\eta\lambda Q_q^{-1}F_f$,
using the inverse on the orthogonal complement
and the full slow grading in the fast operator.
Its contribution from the fast part converges to
$-F_f$ by the same bounds and $b\to q$ at fixed $y$.
The slow action tends to zero. In detail, the
center derivatives are bounded before multiplication
by $\eta$, and the coefficient of $D_{\mathfrak s,u}$
after that multiplication is $\eta L=L^{-1/2}$.
A fixed spin operator applied to a kernel vector
need not preserve that kernel. For this estimate
one also needs the internal bracket multiplier in
$L^2$ on the vector. It follows together with
\eqref{eq:ksomega} by summing the localized flat
square estimate in KS11 below. Thus all bounded
spin coefficients of $F_f$ and the fast inverse
are allowed. The tube cutoff and remainder terms
satisfy the estimates already given with the extra
factor $\eta$. These arguments apply first on a
local patch, extending the functions by compact
support there. Central equivariance of the correction
follows from the construction or by averaging the
local formulas. Sum a finite partition on the
center support and transport through $W_{\mathfrak l}$.
The product rule terms in the limiting output sum
to zero for derivatives landing on the partition.
The leading products agree under the normal-bundle
transitions. This proves \eqref{eq:kslift}. All
dependence on previously known kernel estimates is
on a \emph{strictly smaller} rank.

\section{Profiles, annular contraction and induction on rank}
\label{sec:ksann}
\claim{KS9}{All the mass assigned to a proper stratum}
We make the induction hypothesis precise. For every
smaller-rank compact semisimple algebra $\mathfrak s$
assume its flat kernel is finite dimensional, its
vectors have the regularity and bracket bounds used
in KS8, and
\begin{equation}
 \|\mathbf1_{|y|\le R}(1-P_{\mathfrak s})v\|
             \le C R\|D_{\mathfrak s,u}v\|,\qquad R\ge1.
                                                       \label{eq:ksball}
\end{equation}
Here $P_{\mathfrak s}$ is the orthogonal projection onto
that kernel. These statements start with the zero
algebra, where the left hand side vanishes. The
inequality is unchanged with Hilbert spectators by
squaring and integrating, or by summing in a basis.

Suppose $L\to\infty$ and inner-equivariant fields
$\psi_L$ have locally bounded norms and locally bounded
$\mathcal A_L(m)$ graph norms on the scaled punctured
space. The fields themselves need only belong to local
charge domains, meaning the stated property on cutoffs.
Pass to a subsequence with a limiting norm measure
in the scaled quotient, against compactly supported
continuous tests there. This is possible by a compact
exhaustion and local boundedness on the quotient
by a compact group. The limit is supported on the
commuting set by the raw estimate of KS7 on compact
sets away from zero. On each proper stratum its
restriction is precisely
\[
                   \|F_{\mathfrak l}(q)\|^2\,dq
            \quad\text{pushed forward to }B_{\mathfrak l}/W_{\mathfrak l}
\]
for a locally square integrable equivariant profile
of type \eqref{eq:ksprof}. The integral convention
is that of KS8. In particular its squared norm
on any compact annulus is bounded by the mass there.
There is no measure on an extra set of unresolved
scales. For the tests of KS8,
\begin{equation}
      \langle J_{\mathfrak l,L}f,\psi_L\rangle
                    \longrightarrow
                         \langle f,F_{\mathfrak l}\rangle,
 \qquad
      \langle w_L,\psi_L\rangle
                    \longrightarrow
                         \langle f,F_{\mathfrak l}\rangle .
                                                       \label{eq:kspair}
\end{equation}
Use tubes bounded above and away from zero in scaled
radius on each compact test support. If additionally
$\mathcal A_L(m)\psi_L\to0$ locally in norm, then
\begin{equation}
                d_{\mathfrak z,u}(m)F_{\mathfrak l}=0
                     \quad\text{weakly on }B_{\mathfrak l}.
                                                       \label{eq:ksfree}
\end{equation}

\paragraph{Proof.}
Localize once on a fixed tube patch with a smooth
cutoff equal to one on a smaller patch. The coefficient
$f_L$ in KS7 on this fixed patch satisfies
\[
 \|\mathbf1_{|y|\le\epsilon L}(1-P_{\mathfrak s}) f_L\|
                     \le C\epsilon\qquad(\epsilon L\ge1).
\]
There is no cutoff of width $\epsilon L$ in the
differentiation that led to KS7, so the constant
is independent of $\epsilon$. The functions
$P_{\mathfrak s} f_L$ take values in a fixed finite
space and have bounded local $H^1$ norm in $q$
by \eqref{eq:kslocal}. Rellich compactness gives
strong convergence on smaller compact patches after
subselection. Denote that limit by $F_{\mathfrak l}$.
Thus the leading product with this profile captures
the norm on the stratum. To see this, first localize with a continuous
center bump and a cutoff in $Y$ equal to one at
zero and vanishing outside $|Y|<2\epsilon$.
Also insert a fixed normal cutoff supported in the
smaller patch and one near normal zero. It can be
removed in the limit by \eqref{eq:kskin}. The first
line of \eqref{eq:kslocal} and the unit fiber norm
reduce the integral to the one with $f_L$ in
product measure. Replacement by $P_{\mathfrak s} f_L$
has error $O(\epsilon)$ in that integral by the
preceding bound and uniform norms. For the latter
part the integral tends to that of the center bump
against $\|F_{\mathfrak l}\|^2$, by strong convergence
and $y/L\to0$ on fixed internal vectors. First take
the limit at each fixed cutoff, then decrease
$\epsilon$ to zero. Bounded convergence on the
limiting measure, or monotone cutoffs, gives exactly
the restriction to the stratum, since commuting
tuples there have no normal component by
\eqref{eq:ksz}. Local norm limits are asserted
on compact interiors and are then exhausted over
the stratum.

Pairing with $\lambda\chi_b f$ in KS8 selects the same
kernel coefficient up to vanishing tails of the fixed
test. Indeed removing the tube cutoff in the pairing
costs $o(1)$ by concentration of the test and a fixed
local norm bound. The fast and internal pairings
then give the weak limit just constructed. The same
holds for $J$ and $w_L$ by norm approximation.
This proves \eqref{eq:kspair}. On patch overlaps
these tests identify the same coefficient with the
correct normalizer action. This also shows independence
of the initial larger cutoff and allows a single
diagonal subsequence on a countable exhaustion of
the finitely many types. Finite lists and their
polarized norm measures can be treated simultaneously.
Equivariance of the leading lifts gives the same
transport of the profiles under any fixed symmetries
of the input. For example, this follows by transforming
the test against the same sequence for an invariant
input. Finally pair $\mathcal A_L(m)\psi_L$ with
$w_L$, move the charge onto the compact test, and
use \eqref{eq:kslift}. This proves the distributional
identity, first on equivariant tests and then on
all tests by finite averaging.

\claim{KS10}{An exterior contraction on a finite annular window}
We now take $m=0$. Use the actual flat charge
$D=D_u$ at coupling one and write
\[
    A_j=\{2^j\le|x|<2^{j+1}\},\qquad
    a_j=\|\psi\|_{A_j},\qquad b_j=2^j\|D\psi\|_{A_j}
\]
for integers $j$. For any fixed $0<\nu<7/2$ there
are finite constants $j_0,k,C$ such that for all
$j\ge j_0$ and all inner-equivariant local graph
vectors
\begin{equation}
  a_j\le\tfrac12\max_{|i-j|\le k}2^{-\nu|i-j|}a_i
                    +C\max_{|i-j|\le k}b_i .
                                                       \label{eq:kscontract}
\end{equation}
Here and in applying the estimate one can enlarge the
window by fixed buffers. No support restriction at
an outside wall or boundary condition between annuli
is imposed.

Suppose the assertion fails and use $j_0,k,C$ tending
to infinity together. Normalize $a_j=1$ on each
counterexample, put $L=2^j$ and use scaled coordinates.
For every fixed collection of annuli at scaled radii
$2^l$, the norm bound is $2\cdot2^{\nu |l|}$ and the
local norm of $L D\psi$ tends to zero. For local graph
bounds use the bounded commutator with each fixed
scaled cutoff. There is a subsequential limiting
norm measure on the punctured scaled quotient,
with mass at least one on the compact shell
$1\le |X|\le2$ by the compact-set inequality for
vague convergence. By KS9 it is the sum of the
profile measures. Each center solution is a weak
free Dirac solution, and its norm on a dyadic center
annulus is $O(2^{\nu|l|})$. To see the latter bound
even at annular endpoints, use a continuous cutoff
covering the closed annulus inside three consecutive
ones. The comparison of radii on a stratum is
$|X|=|q|$.

The free equation extends across the missing planes
away from the origin. Indeed the $L^2$ norm on
each compact annulus is finite by the measure bound,
and for a fixed compact test the norm of the gradient
of a cutoff removing a radius-$\epsilon$ neighborhood
of those planes is $O(\epsilon^{7/2})$ there,
by codimension nine. Take products of cutoffs for
the finitely many planes and use the first-order
product rule. At the origin in center dimension
$p=9c$, the profile is locally integrable by the
sum of the bounds $C r^{p/2-\nu}$ over shrinking
dyadic annuli. The cutoff commutator error in a
weak test is $O(r^{p/2-1-\nu})$, tending to zero
because $\nu<7/2$. Thus the free equation holds
on the whole center space. Squaring in distributions
gives a harmonic smooth function there. The mean
value bound on balls of radius $R$ centered at any
fixed point is $O(R^{\nu-p/2})$ as $R\to\infty$,
using the annular $L^2$ bounds. It forces every
profile to vanish, contradicting the mass on the
fixed shell. This proves \eqref{eq:kscontract}.
The argument uses only the smaller-rank induction
hypotheses, including when the profile with the
largest Cartan is the only one present.

\claim{KS11}{Exterior weights, inner kernel and the next rank}
Consider first a local solution on the whole
space with $D\psi=0$ and $a_i=O(2^{\nu i})$ for
large $i$. For a given $j\ge j_0$ divide
\eqref{eq:kscontract}, now centered at any index
$i\ge j_0$, by $w_i=2^{\nu|i-j|}$.
Because $w_l/w_i\le 2^{\nu|l-i|}$, the supremum
of $a_i/w_i$ on $i\ge j_0-k$ is controlled by
the finite initial strip $j_0-k\le i<j_0$.
Indeed the supremum is finite by the growth
assumption, and on the rest it is at most one half
the full supremum. Enlarge $k$ to at least one.
This gives
\begin{equation}
       a_j\le C 2^{-\nu j}\|\psi\|_{|x|\le 2^{j_0}},
                            \qquad j\ge j_0 .           \label{eq:kstail}
\end{equation}
Hence the solution is square integrable, and belongs
to the self-adjoint kernel by testing against the
whole compact core. The same estimate on that kernel,
combined with local elliptic compactness, makes
its closed unit ball compact, hence the dimension
finite. In particular the statement is not just
a weighted estimate under a prior kernel count.
With a source and finite
$\sup_{i\ge j_0-k}a_i/w_i$ the same argument gives
\[
     a_j\le C2^{-\nu j}\|\psi\|_{|x|\le 2^{j_0}}
               +C'\sup_{i\ge j_0-k}2^{-\nu|i-j|} b_i .
\]
The constant absorbs the fixed window factor $2^{\nu k}$.

For a kernel vector apply the localized flat-square
identity with a cutoff equal to one on each large
annulus, supported on a fixed enlargement and with
gradient $O(2^{-j})$. The kinetic and bracket norm
squares there are bounded by $C(2^j+2^{-2j})$
times the squared norm on the enlargement, since
the spin multiplier is at most $C2^j$ there.
Use \eqref{eq:kstail} for any $\nu>1/2$ below
$7/2$ and sum. Local ellipticity handles the
interior and gives smoothness. This proves
\eqref{eq:ksomega} and the extra $L^2$ bracket
bound required in the correction of KS8.
It also gives $|x|^\alpha\psi\in L^2$ for every
$0\le\alpha<7/2$ by taking $\nu>\alpha$.
All statements for the current rank are obtained
before using them in any higher-rank lift.

\paragraph{The estimate on the orthogonal complement.}
Take $1<\nu<7/2$, include the ball $|x|<2$ as
index zero and use $A_i$ for $i\ge1$. We claim
\begin{equation}
       \sup_{i\ge0}2^{-i}a_i\le C\|D\psi\|,
               \qquad\psi\in D(D),\
                       \psi\perp\mathcal K(\mathfrak g). \label{eq:kshardy}
\end{equation}
Otherwise normalize the supremum to one with
$\|D\psi\|\to0$. Increase $j_0$ so $j_0-k\ge1$.
Dividing \eqref{eq:kscontract} by $2^j$ bounds
every exterior term by $1/2+C2^k\|D\psi\|$.
A fixed inner ball must therefore carry a nonzero
norm along a subsequence. Local graph bounds
and Rellich give a strong local limit, a nonzero
weak solution with growth at most $O(2^j)$.
Equation \eqref{eq:kstail} puts it in the kernel.
But orthogonality passes to this limit since the
tail pairing with any kernel vector is controlled
by $C\sum_{i\ge J}2^{(1-\nu)i}$ using the same
estimate on that vector. This is a contradiction.
Squaring and summing \eqref{eq:kshardy} up to radius
$R$ gives \eqref{eq:ksball} for the current algebra
by applying it to the kernel complement. This closes
the induction on rank.

The proof extends the weighted argument to every
fixed compact semisimple metric algebra, without
a simultaneous induction on the kernel count.
It shares the threshold-profile strategy with T
Section 6. The exponent barrier here is the
removability test at a nine-dimensional center
origin. It does not assert that every physical
profile attains that worst exponent.

\section{Rotations and decay of flat ground states}
\claim{KS12}{Singlets, grading and an improved weight}
We use the Sethi--Stern rotation argument, in the
explicit Hasler--Hoppe form also used by T Lemma 2.4.
For a real skew spatial matrix $F$ set
\begin{align*}
 S(F)&=\tfrac14\sum F_{ij}\gamma_i\gamma_j,\qquad
 J(F)=p\cdot Fx+\tfrac i2\theta^t S(F)\theta,\qquad
                      p=-i\partial,\\
 P_i(F)&=\tfrac1{16}\sum_j F_{ji}\gamma_j+
                  \tfrac1{112}\sum_{jk} F_{jk}\gamma_{ijk},
 \qquad M_v(F)=\sum_i\theta_{P_i(F)v}(x_i).
\end{align*}
Here $\gamma_{ijk}$ is the antisymmetrized product,
and the spin bilinear sums colors. On smooth compact
tests,
\[
                J(F)=\sum_{v}\{D_v,M_v(F)\}
\]
where $v$ runs over an orthonormal real spin basis.
In fact $\operatorname{tr}(\gamma_j P_i)=F_{ji}$
and the trace pairing of a bivector with $P_i$
vanishes. In the differentiated term
$\sum_i\gamma_i P_i^t=-S(F)/2$. The one-gamma term
contributes $-S(F)/4$, and in the three-gamma term
each distinct pair permits seven other indices with
the minus sign of transposition. This proves the
identity for every metric bracket here.

By KS11 the flat kernel is finite dimensional
and rotation invariant by covariance, so all
its vectors lie in the generator domains.
Pair the identity on two kernel vectors, inserting
a smooth radial cutoff $\chi_R$ on the output.
The terms with a charge on a kernel vector vanish.
Moving a charge produces commutator errors bounded
by a fixed constant times the product of the $L^2$
tails in $R\le|x|\le2R$, since
$|M_v|\le C|x|$ and $|\nabla\chi_R|\le C/R$.
All products with the cutoff are justified by local
smoothness. Letting $R$ grow gives zero matrix
elements of $J(F)$ on the kernel. These generators
preserve it, so the connected spin action is trivial.
On the subgroup $\operatorname{Spin}(3)\times
\operatorname{Spin}(6)$ preserving $T_0$ the spin
action is the ordinary exterior action, since the
infinitesimal implementers can differ only by a
character and the groups are connected semisimple.
The central minus one in the first factor acts as
fermion parity. Thus every flat kernel vector is even.

\paragraph{The stronger annular estimate on singlets.}
With $\operatorname{Spin}(9)$-invariant inputs
\eqref{eq:kscontract} holds for every $0<\nu<9/2$.
No multiplicity hypothesis on a smaller factor is required. Indeed use KS9 on the same
counterexample sequence. The leading vacuum is
spin covariant by KS5 and every internal kernel
has trivial spin as just proved. Thus each limiting
profile is invariant under simultaneous center
rotation and the corresponding action on the center
spin. At $c\ge2$ the previous proof is unchanged
since $p/2-1\ge8$. At $c=1$ it remains to rule
out a weak free solution in nine dimensions on
the punctured space with the stated shell bounds.
It is harmonic there by the free square.

For clarity, the single-center spin module under
$\operatorname{Spin}(9)$ has character
\[
   \operatorname{Sym}_0^2(\mathbb R^9)
             +\Lambda^3(\mathbb R^9)
             +(\mathbb R^9-1)\otimes\mathbf{16}
\]
in the complex representation ring. Here $\mathbf{16}$
is the spinor and the third term means the
gamma-traceless part. An elementary check is as
follows. In four torus variables $t_i$ let vector
weights be $0,\pm e_i$, spinor weights
$(\pm1,\pm1,\pm1,\pm1)/2$ and denote their
characters by $V,S$. The Clifford character is
the product of the eight factors
$t^{w/2}+t^{-w/2}$ taking one spinor weight $w$
per sign pair. Expanding this finite product gives
\[
 \tfrac12(V^2+V(t^2))-1+
     \tfrac16\big(V^3-3V V(t^2)+2V(t^3)\big)+(V-1)S .
\]
For a direct enumeration start with coefficient one
at weight zero. For each of the eight sign vectors
beginning with $+1$, replace each coefficient by
the sum of its two neighbors at plus and minus that
sign vector in quarter-weight units. The same arrays
on the right count unordered pairs and strictly
increasing triples of the nine vector weights, then
remove one zero weight and add the indicated signed
tensor product. A finite exact control accompanies
this identity. In particular there is neither a
trivial nor a vector component. For the first two
summands this follows directly from orthogonal
tensor symmetry, for the third by central parity.

Project the harmonic solution onto each spherical
harmonic degree $l$ on $\mathbb R^9$. The radial
coefficients are linear combinations of $r^l$
and $r^{-7-l}$ by the radial Laplacian. The first
power is excluded at infinity by $\nu<9/2$.
The second is excluded at zero for $l\ge2$ because
its shell norm has exponent $-5/2-l$. Degrees zero
and one cannot give invariant fields by the preceding
spin calculation. Thus every profile vanishes,
the contradiction in KS10. As a consequence
\begin{equation}
         |x|^\beta\omega\in L^2
     \qquad (\omega\in\mathcal K(\mathfrak g),\
                            0\le\beta<9/2).
                                                       \label{eq:kssintail}
\end{equation}
As before, this does not determine a nonzero leading
tail or any splitting coefficient.

\claim{KS13}{The massive charge and its angular shifts}
We record the algebra needed to pass from one charge
to the physical Hamiltonian. See also the separate
massive calculation M1--M2 and T Proposition 2.1.
With $\gamma$ volume $+1$, put
\[
           R(u)_{ij}=s_j u^t\gamma_i\gamma_j T_0 u .
\]
On the inner-equivariant compact core
\begin{equation}
             D_u(h,m)^2=H(h,m)+m J(R(u)).              \label{eq:ksang}
\end{equation}
To check it, G1 gives the flat terms. The mass square
is $m^2\sum_i s_i^2 |x_i|^2/2$ and the mixed
interaction is $-6hm([x_1,x_2],x_3)$. Indeed for
distinct indices the Clifford coefficient is
proportional to the cyclic sum of the $s_i$ times
$u^t\gamma_i\gamma_j\gamma_k T_0u$. With one first-block
index the sum vanishes, and with zero or two the
matrix is skew. With all three the product is $-I$.
The mixed derivative term gives the stated orbit
generator since $R$ is skew within either block and
zero between blocks. For its differentiated coefficient,
put $C=\sum_i s_i\operatorname{skew}
 ((\gamma_i u)(\gamma_i T_0 u)^t)$.
For a skew gamma monomial $B_I$ of degree $r=2,3$
conjugation by each $\gamma_i$ gives
\[
 \operatorname{tr} B_I^t C=
       -2(-1)^r\left(\sum_{i\in I}s_i\right)u^t B_I T_0u .
\]
For triples only $T_0$ contributes, by $-12$,
and for pairs the result is $-4R(u)_{ij}$.
These matrices span the skew space and have squared
norm sixteen. Thus $C=-3T_0/4-S(R(u))/2$.
The term $-im\theta^t C\theta$ gives the spin part
of the angular shift and the scalar-label mass
potential $3im\theta^t T_0\theta/4$. Finally $R$
averages to zero over a spin basis. This verifies
the identity with the averaged Hamiltonian. It
also holds on abelian center charges.

For fixed positive mass the rotation group preserving
the split is compact and commutes with $H(h,m)$.
Choose the real unit $u$ in the plane on which
$\gamma_{12},\gamma_{45},\gamma_{67},\gamma_{89}$
act identically. The product of the three commuting
projectors comparing the first complex structure
with each other one has trace two by gamma
orthogonality. On this plane $\gamma_3=1$ by the
volume convention, so
\[
        R(u)=-2E_{12}+E_{45}+E_{67}+E_{89},
\]
where $E_{ij}$ has upper entry $+1$. The off-diagonal
root components vanish by torus weights, equivalently
by invariance of $R(u)$ under the codimension-one
subtorus fixing $u$. No root of the spatial group
vanishes on that whole subtorus.

The operator $D_u(h,m)^2$ strongly commutes with
these four torus rotations, even though $D_u$
need not itself commute with them. Indeed by
\eqref{eq:ksang} the square form $\|D_u\psi\|^2$
is invariant on the compact core, so the unitaries
preserve its closure. On each weight subspace
$\tau=(j,b_1,b_2,b_3)$ the square is the self-adjoint
Hamiltonian plus the scalar $m(-2j+\sum b_i)$.
This follows by restricting the identity of forms,
since torus averaging with a character preserves
the compact core and provides a form core on each
weight. This argument does not sum two unbounded
operators on an unverified domain.

\paragraph{A uniform gap at zero.}
On any such weight space positivity of all rotated
squares implies
\[
               H(h,m)\ \ge\ m(2|j|+\max_i |b_i|).
\]
The first rotation sign is free by the Weyl group
of $\operatorname{Spin}(3)$ and the other three
can undergo any even set of sign reversals. Average
two choices to retain just the desired one of
the last three with either sign. On the subtorus
fixed space $j=b_1=b_2=b_3$ the chosen charge commutes
with the subtorus and its square is $H+m j$.
At $j>0$ choosing the first sign negative and
two of the others negative gives $H\ge3mj$.
At $j<0$ the opposite extreme gives $H\ge-5mj$.
Thus the square is at least $4m|j|$ there.
The orbital weights are integral and the spin weights
are integral on even vectors and half-integral
nonintegral on odd vectors, by the central elements
of the spin rotations. In particular odd vectors
on the fixed space have squared charge at least
$2m$. Every positive part of an odd self-adjoint
charge square pairs the two parities by its polar
isometry, hence the same gap holds for the orthogonal
complement of its kernel there. All zero vectors
of $H$ are rotation singlets by the weight bound
and invariance under the full rotation group.
Conversely a zero of the restricted charge must
have $j=0$ and then lies in $\ker H$. Combining
the weight bounds with the gap on the all-zero
weight space gives
\begin{equation}
      H(h,m)\ \ge\ m(I-P_{\ker H(h,m)}),
       \qquad \ker H(h,m)=\ker D_u(h,m)
                       \big|_{\text{subtorus fixed}} .
                                                       \label{eq:ksgap}
\end{equation}
All these kernels are even. In particular the
massive zero comparison below need not infer a
positive gap from convergence of an index.
The weight calculation in M2 gives this gap independently of the profiles.

\needspace{10\baselineskip}
\begin{corollary}[Selecting the surviving subspace]\label{cor:cutoff}
In the original coordinates let $P_m$ be the ground projection of $H(1,m)$, $P=P_0$, and $X_R=\mathbf1_{\{|x|\le R\}}$. For $0<m\le1$ and $1\le R\le m^{-1/2}$,
\begin{equation}
 \|P_mX_RP_m-P\|\ \le\ C\big(\sqrt m+R^{-2}+m R^2\big).
 \label{eq:select}
\end{equation}
If $R\to\infty$ and $\sqrt m\,R\to0$, the spectral projection of $P_mX_RP_m$ above $1/2$ converges in norm to $P$. At $R=m^{-1/4}$ both the compression and its spectral projection differ from $P$ by $O(\sqrt m)$ in norm. All estimates are at fixed algebra.
\end{corollary}
\begin{proof}
Put $L=m^{-1/2}$ and $Q=P_m$. The only estimates needed are the massive gap and the flat estimates of KS11. Finite dimensionality and the moment bound there give $\||x|^2P\|<\infty$. Thus $\|(1-X_a)P\|\le C a^{-2}$ for $a\ge1$. On a flat kernel vector the only contribution to the massive charge is $m\mathcal B_u(x)$. The moment estimate justifies using this vector in the massive form by smooth radial truncation and the charge product rule. Averaging the squared norms and using \eqref{eq:ksgap} gives
\[
 m\|(1-Q)P\|^2\le\|H(1,m)^{1/2}P\|^2\le C m^2 .
\]
For the converse estimate choose a smooth radial multiplier $\eta_L$ between zero and one, equal to one on the ball of radius $L$, zero outside radius $2L$, with gradient bounded by $C/L$. Every massive charge annihilates $Q$ by the definition of the averaged form. Hence for one real unit label,
\[
 D_u(1,0)\eta_L Q=[D_u(1,0),\eta_L]Q-m\mathcal B_u(x)\eta_L Q,
 \qquad \|D_u(1,0)\eta_L Q\|\le C/L .
\]
The product belongs to the flat charge domain by G1. On the support of $\eta_L$ the two charges differ by a bounded multiplier. Apply \eqref{eq:ksball} at the full rank, now proved in KS11. Since $X_R(1-\eta_L)=0$,
\[
 \|X_R(1-P)Q\|\le CR/L+\|P(1-\eta_L)\|
                         \le C(R/L+L^{-2}).
\]
Insert $P+(1-P)$ on both sides of $X_R$ between the two copies of $Q$. The $P,P$ block differs from $QPQ$ by at most $C R^{-4}$. Each mixed block has norm at most $C R^{-2}$ because $PX_R(1-P)=-P(1-X_R)(1-P)$. The last block has norm $\|X_R(1-P)Q\|^2$, and $\|QPQ-P\|\le2\|(1-Q)P\|$. This proves \eqref{eq:select}.

If the error is $\delta<1/2$, the spectrum of the compression lies in $[0,\delta]\cup[1-\delta,1]$ by the resolvent bound for a projection. Rounding the spectrum to zero and one costs at most $\delta$ more. The rounded projection has range in the massive kernel and commutes with the metric automorphisms. For sufficiently small error its range is equivariantly isomorphic to the flat kernel by polar decomposition. This argument selects a space without choosing a basis or assuming its dimension.
\end{proof}

\needspace{9\baselineskip}
\section{All cluster channels in the spectral limit}
\label{sec:kslimit}
\claim{KS14}{The complete local comparison}
We state the result on the full inner-equivariant
system. Denote the physical Hamiltonian in the scaled
charge convention by
\[
     H_L(m)=L^2 H(1,m/L^2)\simeq H(L^3,m).
\]
For every $m\ge0$ put
\begin{align}
   \mathcal P_*&=\mathcal K(\mathfrak g)\oplus
             \bigoplus_{\mathfrak l\ {\rm proper}}
                              \mathcal P_{\mathfrak l},\nonumber\\
   H_*(m)&=0\oplus\bigoplus_{\mathfrak l\ {\rm proper}}
                  H_{\mathfrak z}(m)\otimes I_{\mathcal K(\mathfrak s)} .
                                                       \label{eq:ksstar}
\end{align}
There is one summand per inner conjugacy type. In
each summand the finite invariance of
\eqref{eq:ksprof} is understood. $H_{\mathfrak z}(m)$
is the abelian Hamiltonian with the indicated mass
on the center. The comparison map $U_L$ is the sum
of the uncorrected $J_{\mathfrak l,L}$ of KS8 with
the reference line $\chi_q$, and the ordinary
inclusion of the full flat kernel in physical
coordinates at the origin. Choose cutoff radii
covariantly across the finite types. The maps
are bounded uniformly in $L$ and
\begin{equation}
       \langle U_L f,U_L g\rangle\to\langle f,g\rangle
                           \quad(f,g\in\mathcal P_*).
                                                        \label{eq:ksiso}
\end{equation}
Indeed use KS8, observing that the fixed flat
kernel vectors concentrate at scaled zero. The
maps are equivariant under all $\Pi$, grading
and spatial rotations, with internal and fast
actions as determined above. They need not be
isometries on moving vectors.

We allow two classes of bounded spectral functions $f$.
\begin{enumerate}
\item A continuous function on $[0,\infty)$ vanishing at infinity.
\item The characteristic function of a bounded interval
whose boundary in $[0,\infty)$ has zero spectral
projection for $H_*(m)$.
\end{enumerate}
Then
\begin{equation}
   \|( f(H_L(m))U_L-U_L f(H_*(m)))v\|\to0
                            \quad(v\in\mathcal P_*).
                                                        \label{eq:ksstrong}
\end{equation}
For $m>0$ the stronger statement is
\begin{equation}
       \|f(H_L(m))-U_L f(H_*(m))U_L^*\|\to0.            \label{eq:ksnorm}
\end{equation}
In particular this applies to the resolvent at $-1$.
It compares operators on the same physical space
using the given identification. At $m=0$, for
a continuous compactly supported inner-invariant
scalar field $B$ on the full tuple space, let $B_L$
evaluate it at $x/L$. Put $B_*$ equal to its restrictions
to all centers and its value at zero. Then
\begin{equation}
    \|B_L f(H_L(0))-U_L B_* f(H_*(0)) U_L^*\|\to0 .
                                                       \label{eq:ksflat}
\end{equation}
Finite matrix-valued fields acting on an independent
spectator are allowed, with matching tensor factors
in the formula. The compact support condition is
retained in the flat comparison. These are fixed-rank
limits with a specified length and observation scale.
They have no assertion at a single positive continuum
energy or for a boundary with an atom.

\paragraph{Strong comparison.}
The limiting charge $D_*(m)$ has zero action on the
first summand and is $d_{\mathfrak z,u}(m)$ on the
others, with internal spectators. It is self-adjoint
with a core of the finite sums of the stated tests
and origin vectors. Indeed the abelian charges have
the constant-symbol proof of G1 and the complement
of $B_{\mathfrak l}$ can be removed from the compact
core by the codimension-nine cutoffs in KS10 followed
by finite averaging. On the origin summand the
identity inclusion has charge error $O(m/L)$
by \eqref{eq:kssintail}. On the other summands
use \eqref{eq:kslift}. Thus the core graph comparison
gives the resolvent transfer of G4 for
$\mathcal A_L(m)$ and $D_*(m)$ and their squares.
Here in the core argument the lift of the resolvent
input $(D_*(m)-i)v$ is $U_L(D_*(m)-i)v$.
The approximants on the output side can use the
small corrected term.

For $m=0$ the squares are the Hamiltonians. For
$m>0$ use the label of KS13. Transfer the continuous
functional calculus of the square on each torus
weight by the constant shift in \eqref{eq:ksang},
using any continuous extension of $f$ vanishing
at infinity to the negative axis. The spectral
identities on that weight have already been
proved by closed forms, including on the origin
where the rotation action is trivial. The leading
maps commute with the weight projections.
Density of finite weight sums and uniform boundedness
give \eqref{eq:ksstrong} for continuous $f$. Approximate
the interval indicator at its boundary as in G4.
This proves \eqref{eq:ksstrong} in the stated classes
without ever assigning a definite torus weight
to a corrected vector.

\paragraph{No remaining bounded-energy mass.}
Here is a compactness form of KS9. Suppose
$\|\psi_L\|$ and $\|H_L(m)^{1/2}\psi_L\|$ are bounded.
Pass to a subsequence with $U_L^*\psi_L\rightharpoonup v$
weakly and limiting scaled norm measure. The components
of $v$ on proper strata are exactly KS9 by
\eqref{eq:kspair}. For the origin take a fixed
smooth cutoff on the scaled ball which is one on
a smaller ball. Its product with $\psi_L$ has
physical flat charge norm $O(1/L)$, by the scaled
massive bound and boundedness of the mass term
on that ball. Equation \eqref{eq:ksball} at the
\emph{full} rank gives a kernel-complement norm
on $|x|\le\epsilon L$ of at most $C\epsilon$, for
fixed small $\epsilon$ and all large $L$. The
projection onto the finite kernel converges in
norm to the origin component of $v$, since testing
against any fixed kernel vector permits removal
of the scaled cutoff by its $L^2$ tail. As in KS9,
first test the restricted mass by continuous cutoffs
at each fixed $\epsilon$ and then let $\epsilon$
decrease. The atom at zero is precisely the squared
norm of that component. This proves full exhaustion
on compact scaled sets, including the origin.

For $m>0$ the scaled measures are tight by KS3,
so $\|\psi_L\|^2\to\|v\|^2$. Equations
\eqref{eq:ksiso} and the weak convergence of
$U_L^*\psi_L$ give
\[
                       \|\psi_L-U_L v\|\to0 .
\]
For arbitrary $m$ we instead have
\begin{equation}
               \|B_L\psi_L-U_L B_* v\|\to0.            \label{eq:kslocalcomp}
\end{equation}
For a scalar field, the norm follows from the
compactly tested measure equality with $|B|^2$.
The cross term follows from
$\|(B_L U_L-U_L B_*)w\|\to0$ for every fixed $w$,
using continuity and domination in the tubes,
and likewise for the adjoint field. For a finite
matrix use the same argument on the polarized
measures of the finite list of columns. Polarization
is legitimate by simultaneous subsequences as
in KS9. Compactness of the coefficient spaces is
used here. One cannot simply invoke Rellich compactness
on an unbounded multiplicity index.

\paragraph{From sequences to operator norm.}
First use interval functions, or continuous functions
of compact spectral support. Given any unit sequence
$z_L$, pass to a subsequence with
$U_L^* z_L\rightharpoonup z$ and put
$\psi_L=f(H_L(m))z_L$. The energy bound just used
holds and by \eqref{eq:ksstrong} for the conjugate
function the profile is $v=f(H_*(m))z$. For positive
mass $f(H_*(m))$ is compact by the center oscillators
and the finite kernel dimensions. For zero mass
$B_* f(H_*(0))$ is compact by the free bounded-band
derivative bound and Rellich on bounded balls,
also after finite group projection. Thus replacing
$z$ in these expressions by $U_L^*z_L$ changes
the output by a norm tending to zero. Apply the
previous paragraph and the uniform bound on $U_L$.
This proves \eqref{eq:ksnorm} and \eqref{eq:ksflat}
by contradiction on unit sequences. Uniform
approximation removes the compact spectral support
restriction for continuous $f$.

\claim{KS15}{What the limit resolves}
At $m>0$ every bounded interval with boundary off
the limiting spectrum gives eventually the same
finite dimension and the same representation of
$\Pi$, grading and the split spatial rotation
group as in \eqref{eq:ksstar}. Indeed let $P,P_L$
be the model and physical projections. By
\eqref{eq:ksiso} and \eqref{eq:ksstrong},
$P_L U_L$ is injective on the finite range of $P$
for large $L$. If the physical range were larger
there would be a unit vector there killed by
$P U_L^*$, contradicting \eqref{eq:ksnorm}.
Taking the polar part of the intertwiner identifies
the actions. In particular this establishes more
than convergence of a signed trace on the invariant
weight.

At $m=0$ write $P_L$ for the scaled physical band $[a,b]$, $0<a<b$, and $P_*$ for the corresponding free sum. Then
\begin{align}
  &\|P_L B_L P_L-U_L P_* B_* P_* U_L^*\|\to0,\nonumber\\
  &\|P_L B_L P_L\|\to\|P_* B_* P_*\| .                \label{eq:kscompress}
\end{align}
For the first assertion multiply \eqref{eq:ksflat}
on the left by $P_L$ and use \eqref{eq:ksstrong}
uniformly after the compact operator $B_* P_*$.
For the second use finite-rank approximation of
$P_* B_* P_*$, on which the Gram matrices of the
input and output images converge to the correct
ones by \eqref{eq:ksiso}. For Hermitian fields
the extreme spectral values with zero included
obey the corresponding comparison by the same
argument. The magnitude
in \eqref{eq:kscompress} can depend on a proper
cluster of several coincident constituents.

These statements pass to a finite multiplicity and
finite diagram projection by covariance and restriction.
For an arbitrary separable multiplicity and no extra
energy, the estimates in operator norm for the
Hamiltonian alone persist on tensoring with its
identity and averaging the finite action. For a
compactly supported continuous equivariant field
valued in \emph{bounded} multiplicity operators,
approximate it uniformly by finite sums of scalar
fields times fixed bounded operators, using a finite
partition of unity on the compact support and a
slightly larger compact neighborhood. Average to
impose the inner invariance and the finite symmetry.
The operator-norm estimates for the sums follow
from those on the inner system by tensoring and
the triangle inequality. The fixed-vector strong
and isometry comparisons give the lower norm bound
after restriction. The comparison field on the
model can be tested on any two fixed unit vectors,
and for finite sums of compact spatial operators
tensored with a bounded operator one may approximate
these vectors by finite tensors and use spatial
compactness. The upper bound follows by approximating
the spatial factors by finite rank with finitely
many symmetry translates. Thus \eqref{eq:kscompress}
holds for these fields as well, with the corresponding
model restricted to the same finite symmetry condition.
No finite trace assertion is made on infinite
multiplicities.

\section{The equivariant threshold count}
\label{sec:kscount}
\claim{KS16}{What the comparison at zero says}
Use $m=1$. The abelian center in \eqref{eq:ksstar}
has oscillator frequencies $2,2,2,1,\ldots,1$
per color, with zero-point energy six. The mass
fermion term $3i\theta^t T_0\theta/4$ has ground
energy $-6$ and excitation spacing $3/2$ per
occupation, with eight independent occupations.
Thus its joint ground is the single normalized
center Gaussian times the empty vector. It is even
and fixed by every orthogonal center map in the
specified convention. The first nonzero energy
of the unrestricted oscillator is one, so the
same gap lower bound survives finite projection.
For $[0,1/2]$ the boundary relative to the positive
half-line misses the limiting spectrum.
By \eqref{eq:ksgap} and KS15 the massive physical
kernel, for all sufficiently large $L$, has precisely
the representation
\begin{equation}
     \mathcal K(\mathfrak g)\ \oplus\
       \bigoplus_{\mathfrak l\ {\rm proper}}
                  \mathcal K(\mathfrak s)^{W_{\mathfrak l}} .
                                                       \label{eq:kslimitker}
\end{equation}
Here and below the direct sum includes all inner
types, permuted by $\Pi$ with the appropriate
transport on stabilizers. The action on the center
vacuum and on the transverse line contributes no
character. If a finite stabilizer acts nontrivially
on an internal space, invariants really are required.

We now use a separate dependency. The massive
calculation M1--M5 above gives, in the
same lift and grading, the equivariant identity
\begin{equation}
             \ker H(h,1)\simeq \mathbb C[\mathcal E(\mathfrak g)]
                     \quad(h>0).                       \label{eq:ksmassidx}
\end{equation}
Only its index for the rotation-fixed charge is
needed, because KS13 makes that index equal to the
entire positive-mass kernel. This is a substantive
input to the count, including its stabilizer sign.
The limit, exterior estimates and compactness above
do not use it. A nonequivariant integer alone could
lose the effect of diagram operations in the
proper terms of \eqref{eq:kslimitker}.

\claim{KS17}{Subtraction by the centralizer of a triple}
Here is a compact-group proof of the orbit identity
needed for this subtraction. It is the distinguished
Levi description familiar from the Bala--Carter
classification. We include the proof to keep track
of the finite quotients and covariance.

For any homomorphism $\rho$ take a maximal torus $S$
of the identity component of its centralizer in
$G_0$. Put $\mathfrak l=Z_{\mathfrak g}(S)$. The
image of $\rho$ is contained in $\mathfrak l$ and
in fact in $\mathfrak s$, since its source equals
its own commutator algebra. The Lie algebra of $S$
equals $\mathfrak z$. It is contained in the center
of $\mathfrak l$ by definition, and every further
central direction commutes with $S$ and $\rho$ and
would enlarge the torus. Similarly the centralizer
of $\rho$ in $\mathfrak s$ is zero. Conversely, from
a distinguished homomorphism into $\mathfrak s$
the central torus with Lie algebra $\mathfrak z$
is maximal in the centralizer of $\rho$. Any
enlargement would give a new commuting direction
in $\mathfrak l$ outside $\mathfrak z$. The
central torus is closed since it is the connected
center of a compact group.

All such choices of maximal torus are conjugate
inside the connected centralizer of $\rho$.
Therefore for a given $\mathfrak l$ the residual
inner equivalence is by the normalizer $N$ of its center $\mathfrak z$.
The pointwise stabilizer $C=Z_{G_0}(\mathfrak z)$ acts on $\mathfrak s$
through the full inner group, so after the inner
quotient this leaves $W_{\mathfrak l}$. These
facts also apply to the zero homomorphism using a
Cartan Levi, and to zero-dimensional center using
$\mathfrak l=\mathfrak g$. It follows, compatibly
with every metric automorphism, that
\begin{equation}
   \mathcal E(\mathfrak g)
       \simeq \mathcal E_*(\mathfrak g)
        \ \sqcup\!
          \coprod_{\mathfrak l\ {\rm proper}}
                \mathcal E_*(\mathfrak s)/W_{\mathfrak l}.
                                                       \label{eq:ksbala}
\end{equation}
Finiteness follows also from the compact triple
argument in the massive calculation or the
finite distinguished lists below by rank induction.
When an element of $\Pi$ carries a chosen representative
to a conjugate representative, returning by an
inner map is well defined on these quotients. The
same ambiguity acts trivially on the invariant
space in \eqref{eq:kslimitker}.

Induct on rank, retaining the \emph{representation}
statement \eqref{eq:kstarget}. At a smaller algebra
the isomorphism can be chosen equivariant under its
entire metric automorphism group. Use one such
choice per isometry class and transport it. This
is coherent because two identifications differ
by a metric automorphism. In particular it intertwines
the induced $W_{\mathfrak l}$ actions and all
transport by $\Pi$. The invariant subspace of
a finite permutation representation is the
permutation space on its orbits, by normalized
orbit sums. The proper terms of \eqref{eq:kslimitker}
therefore already account for the second part of
\eqref{eq:ksbala}. Equations \eqref{eq:ksmassidx}
and \eqref{eq:kslimitker} identify the two full
representations. Cancellation of the common terms
in finite-dimensional unitary representations
gives \eqref{eq:kstarget}. Parity and spatial spin
are KS12. This is the claimed subtraction in Theorem~\ref{thm:main}, using the massive index and the spectral comparison above.
There is no argument here treating one branch of
a massive potential minimum as evolving individually
to a specified threshold wavefunction.

\claim{KS18}{Classical types and products}
For $\mathfrak{su}(N)$, decompose the defining
unitary space into irreducible $\mathfrak{su}(2)$
modules with complex multiplicities $m_j$ at
dimension $j$. The commutant in traceless skew
matrices has dimension $\sum m_j^2-1$.
It vanishes only for a single irreducible.
Thus the count is one, including the trivial
one-color convention for relative motion.
This recovers T's claimed number by an argument
that shares T's deformation strategy.

For an orthogonal defining space, on the complexified
space the odd-dimensional irreducibles carry a
symmetric invariant form and the even-dimensional
ones a skew form. This follows from symmetric
powers of the defining symplectic doublet. To
obtain a symmetric defining form the multiplicity
form must have the same type. The commutant is
a sum of orthogonal algebras on the former
multiplicities and symplectic algebras on the
latter. Thus its vanishing means exactly a
partition into distinct odd dimensions. Conversely
the corresponding real irreducibles give all these
orthogonal homomorphisms. Each class is one orbit
under the connected orthogonal group since a sign
on any odd block centralizes the map and reverses
orientation. For the symplectic defining form the
roles reverse. The answer for compact
$\mathfrak{sp}(r)$ on complex dimension $2r$ is
the number of partitions of $2r$ into distinct
even parts, equivalently of $r$ into distinct
parts. The stated decompositions are unique up
to isometric equivalence by the real and quaternionic
forms of the irreducibles, or by unitary
diagonalization on the multiplicities. No
orientations or continuous parameters are counted.

The diagram action on each of these simple
distinguished lists is trivial. This is clear
for type A and for the orthogonal reflection just
discussed. For triality in $D_4$, the two possibilities
are $7+1$ and $5+3$. They have different embedding
norms, proportional to $\sum j(j^2-1)$ over the
blocks by the trace of the squared Cartan element.
The trace metric is proportional to the invariant
Killing metric, so triality cannot exchange them.
For a product, the distinguished set is the Cartesian
product of the simple lists, since centralizers
split. Permuting isometric ideals permutes the
entries, with no exterior sign on the even kernels.
The exceptional count and its diagram test are
verified separately.

\paragraph{A worked subtraction in type $D_4$.}
For $\g=\mathfrak{so}(8)$ the diagram group is $S_3$. Let $\tau$ be a transposition and $\sigma$ a three-cycle. The following are characters on the three conjugacy classes. The first two rows count fixed labels. Their difference describes the flat kernel if the spectral comparison holds.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Representation & $1$ & $\tau$ & $\sigma$\\
\midrule
All homomorphism classes & 12 & 8 & 6\\
Proper Levi contributions & 10 & 6 & 4\\
\midrule
Difference & 2 & 2 & 2\\
\bottomrule
\end{tabular}
\end{center}
To obtain the first row, list partitions of eight with every even part occurring an even number of times. Each very even partition, $(4,4)$ or $(2,2,2,2)$, gives two inner classes \cite[Ch.~5]{CM}. If an odd block occurs its negative identity supplies an orientation-reversing element in the centralizer. Otherwise the centralizer in the orthogonal group is a product of connected symplectic groups and the orthogonal orbit splits. For each block of size $k$ put the weights $k-1,k-3,\ldots,1-k$ into a common list. Write its four largest entries as $a,b,c,d$ in decreasing order. The dominant labels are
\[
 (a-b,\ b-c,\ c-t,\ c+t),\qquad t\in\{d,-d\}.
\]
This is the simple-root evaluation on a Cartan element, allowing even sign changes only. Triality permutes the first, third and fourth entries. There are six fixed labels and two orbits of size three, represented by $(2,0,0,0)$ and $(2,2,0,0)$. Thus $\tau$ fixes eight labels and $\sigma$ fixes six.

For the second row, the proper Levi root systems, up to inner conjugacy, are
\[
 \varnothing,\quad A_1,\quad A_2,\quad A_1^3,
 \quad 3\text{ classes of }A_1^2,\quad 3\text{ classes of }A_3 .
\]
Indeed a pair of outer nodes gives either two roots with the same coordinate support or two disjoint supports with one of two relative sign parities. These are three distinct orbits under even signed permutations. For $A_3$ the orthogonal lines are represented by a coordinate vector and by sign vectors of the two parities. Single roots form one orbit, as do adjacent pairs, by permuting coordinates and correcting signs on an unused coordinate. The empty set and the set of three outer nodes are fixed. Every proper derived algebra here has one distinguished class by the type $A$ calculation and products. The last two families are each permuted as three letters. This proves the second row. The two remaining labels, for $7+1$ and $5+3$, are fixed. Corollary~\ref{cor:cutoff} now gives the two large and ten small eigenvalues in the opening example.

A sign error could leave the dimension unchanged. Twisting the proper contribution by the sign representation would give transposition trace $8-(-6)=14$ in dimension two, impossible for an involution. The script \texttt{anc/triality.py} checks both enumerations and this negative control. It does not test the analytic comparison.

\needspace{10\baselineskip}
\section{Exceptional classes with rational certificates}
\claim{KS19}{Exceptional verification and the diagram character}
We supply a finite check of the last Lie-theoretic
part of the comparison. The counts in the table
are known. What the verification adds here is
a procedure to check both bounds from root data,
including explicit rational triples and the action
on the labels, without using a table of nilpotent
orbits as an input.
\[
\begin{array}{c|rrrrr}
 &G_2&F_4&E_6&E_7&E_8\\ \hline
\text{markings}&9&81&729&2187&6561\\
\dim\mathfrak g_0=\dim\mathfrak g_2&2&4&3&6&11\\
\text{triples certified}&2&4&3&6&11
\end{array}
\]
Here subscripts on the algebra are grades of a
complexified triple, and differ from the notation
$G_0$ for the compact inner group.

A complex triple gives a compact homomorphism
up to complex inner conjugacy. Indeed restrict
to the compact real form of its source, integrate
from the simply connected compact group and use
conjugacy into a maximal compact subgroup of the
complex adjoint group. If two compact homomorphisms
are conjugate by a complex group element, remove
its compact factor in polar decomposition. For
a remaining factor $\exp(i\operatorname{ad} X)$,
$X$ compact real, reality of the image forces
$\exp(2i\operatorname{ad} X)$ to fix each source
image vector by compact conjugation.
Since $i\operatorname{ad}X$ is Hermitian this
implies the factor already fixes them. Thus compact
inner orbits are detected exactly. Centralizers
of compact homomorphisms complexify.

Write $[h,e]=2e,[h,f]=-2f,[e,f]=h$. Choose $h$
dominant in the real span of the coroots using
the compact form and the Weyl group. Its simple
root values are nonnegative integers by the
$\mathfrak{sl}_2$ weight decomposition. A value
larger than two means every grade-two root avoids
that node, as positive roots have nonnegative
simple coefficients. The same omission holds
at grade minus two. The corresponding fundamental
coweight would commute with $h,e,f$. For a
distinguished triple all labels therefore lie in
$\{0,1,2\}$. Its number of trivial adjoint summands
equals $\dim\mathfrak g_0-\dim\mathfrak g_2$,
and $\dim\mathfrak g_j\ge\dim\mathfrak g_{j+2}$
for $j\ge1$, again by irreducible weight strings.

For a surviving $h$ there is at most one distinguished
orbit. At a triple,
$\operatorname{ad} e:\mathfrak g_0\to\mathfrak g_2$
is invertible, since only trivial summands could
give a kernel. The vectors giving invertible maps
form the complement of a determinant hypersurface
in the complex vector space $\mathfrak g_2$, hence
are connected (use the complex line through any two).
They are a union of open orbits of the connected
centralizer of $h$, by the infinitesimal action.
There is only one orbit and $f$ is unique there
by the Killing-dual invertibility of the map from
grade $-2$ to zero. Conjugate triples have the
same dominant $h$ by compact conjugacy and the
unique dominant representative.

\paragraph{Reproduction of the finite part.}
The program \texttt{anc/exceptional.py} produces the transcript of the rational calculation. Use a spine
of $n-1$ nodes in order and a final leaf attached
to node three for $E_n$ (node two for $D_4$).
Generate the roots by the simple reflections from
the simple roots. In the basis of coroots and
lexicographically sorted root vectors use the
Cartan action, $[E_x,E_{-x}]=-h_x$ and for
$x+y$ a root
\[
 [E_x,E_y]=(-1)^{\sum_i x_i y_i+
                      \sum_{i\ {\rm black},\,j\sim i}x_i y_j}
                 E_{x+y}
\]
in simple coefficients. Black means the color of
the trivalent vertex in the bipartition of the
diagram. Other root brackets vanish. This table
is checked for skew symmetry by construction
(the cocycle exponents in opposite orders differ
by the odd root pairing when the sum is a root).
All simple positive and negative generators act
by derivations on every basis pair in the exact
check. They generate the whole table, since the
opposite simple brackets give the Cartan and new
root brackets have a single nonzero output.
The elements acting by derivations are closed under
bracket by the commutator identity for derivations,
so these tests give all Jacobi identities. A
deliberately altered sign fails them. This realizes
the indicated simple Lie algebra by the Cartan
presentation, equivalently the Serre relations
on the simple vectors and the dimension. The
negative simple vectors are negated for that
presentation.

For $G_2$ take the fixed sums of basis vectors under
the rotation of the three ends of $D_4$. For $F_4$
use the reflection of the $E_6$ spine. The program
checks every automorphism bracket and fixed-sum
expansion. The restricted simple coefficients are
the sums on the orbits. They give distinct nonzero
roots with the printed Cartan matrices and dimensions
$14$ and $52$. One may identify the algebras by the
same Serre presentation. The simple orbit sums
have opposite brackets equal to the negative
summed coroot since no two members of a node
orbit are adjacent, and the Serre vanishings
follow from absence of the indicated higher root
in each string. The action of the Cartan is checked
on the entire basis.

Enumerate every marking and count grades directly,
including both signs of zero roots and the Cartan.
For every survivor solve for $h$ in the coroot
basis, exhibit $e$ with integral coordinates on
the sorted grade-two list and solve $[e,f]=h$
on the sorted grade-minus-two list. Both determinants
and all coordinates are in the transcript. The
choice of trial coefficients plays no role in the
upper bound. Exact arithmetic checks all three
brackets. For example the principal $E_8$ marking
has $h=(92,182,270,220,168,114,58,136)$
and both displayed determinants $24000$. The
only nontrivial exceptional diagram symmetry
is the reflection of $E_6$. Every accepted label
is fixed under it. This completes the verification
of the trivial simple diagram action in KS18
and hence the character in products, subject for
its physical interpretation to KS1--17 and the
massive index.

\paragraph{Running the checks.}
Run \texttt{python anc/exceptional.py} with Python 3 and assertions enabled to print the rational triples and the marking counts. Running \texttt{python anc/angular.py} with NumPy checks the spin decomposition, the rotation identities and the mass signs used in KS12--KS13. The latter check includes a reversed sign. Run \texttt{python anc/triality.py} with assertions enabled for the type $D_4$ example. The analytical steps of the spectral comparison require the arguments above.

\clearpage
\needspace{10\baselineskip}

\end{document}